\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.2in,textheight=9in,centering]{geometry}
\usepackage{amssymb,mathtools,booktabs,tabularx,microtype,needspace}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A boundary barrier for conservative complex-balanced reaction-diffusion systems},pdfauthor={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\asinh}{\operatorname{arsinh}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\blend}{\operatorname{blend}}
\newcommand{\esslim}{\operatorname*{ess\,lim}}
\allowdisplaybreaks[2]
\title[Spatial attraction for complex-balanced systems]{A boundary barrier for conservative\\ complex-balanced reaction--diffusion systems}
\date{December 12, 2026}
\begin{document}
\begin{abstract}
When a boundary equilibrium satisfies the same conservation laws as the initial data, must a solution of a complex-balanced reaction--diffusion system still approach the positive equilibrium? Entropy dissipation alone can leave these two limits indistinguishable. We prove that every global renormalized solution in the sense of Appendix~A for a conservative complex-balanced mass-action system on a smooth bounded connected domain with smooth strictly positive initial data and no flux converges in essential time in \(L^1\) to the positive equilibrium selected by its initial spatial means. We allow unequal positive diffusivities and arbitrary finite dimension and reaction order. Evaluating different groups of scarce species at independent spatial points separates their diffusion terms while preserving the reaction comparisons needed to exclude a return to the boundary.
\end{abstract}
\maketitle

\section{The attraction problem}

Consider a vessel in which several species diffuse and react. Two spatially uniform states can obey every conservation law of the vessel and have zero entropy dissipation, yet one contains all species and the other contains only a few. Why must a solution starting with all species present approach the first state? Positivity at each finite time leaves room for a species to vanish in the limit.

Horn and Jackson \cite{r5} introduced the complex-balance framework for mass-action kinetics. Horn \cite{r6} posed the global attraction question for the homogeneous dynamics. The toric description of the positive equilibria is developed in \cite{r7}. For a single linkage class Anderson \cite{r1} used comparisons of monomials to control approach to the boundary.

In the spatial problem, Fischer \cite{r2} developed the renormalized solution framework. Desvillettes, Fellner and Tang \cite{r3} and Fellner and Tang \cite{r4} studied convergence by entropy dissipation. Fellner and Tang prove exponential convergence in the absence of boundary equilibria. When boundary equilibria are present, they give a sufficient condition along trajectories \cite[Theorem~1.2]{r4}. We allow such equilibria and prove qualitative convergence without imposing that trajectory condition.

\subsection*{Setting}

Let \(\Omega \) be a smooth bounded connected domain of arbitrary finite dimension with normalized volume. Write \(\langle \cdot \rangle \) for the spatial mean. Take finitely many reactions \(\alpha \to \beta \) with nonnegative integral complexes, positive constants \(k\), and field \(R(u)=\sum ku^{\alpha }(\beta -\alpha )\). Suppose a strictly positive vector \(w\) annihilates all reaction vectors and the network is complex-balanced. Give each species a constant diffusivity \(d_{i}>0\), and impose zero normal flux. Let \(u\) be any global renormalized solution in the precise formulation of Appendix~A, with smooth initial concentrations on the closure bounded away from zero. Write \(m=\langle u\rangle \). Two vectors lie in the same class if every linear reaction invariant has the same value on both. Complex balance means that at some strictly positive state the total incoming and outgoing reaction fluxes agree at each complex.

The equations in classical notation are
\[
\partial_\tau u_i=d_i\Delta u_i+R_i(u)\quad\text{in }\Omega,\qquad \partial_\nu u_i=0\quad\text{on }\partial\Omega.
\]

Here \(\tau \) denotes physical time. We use the integral formulation, so no classical boundary trace of a derivative is required. Appendix~A specifies the solution hypotheses used here.

\begin{theorem}[Spatial attraction]\label{main}
Under these hypotheses the class of \(m(0)\) contains a unique positive equilibrium \(q\). It is complex-balanced. Every such solution satisfies
\[
\esslim_{\tau\to\infty}\sum_i\lVert u_i(\tau)-q_i\rVert_{L^1(\Omega)}=0.
\]
\end{theorem}

No bound on the degree, comparison of diffusivities or exclusion of compatible boundary equilibria is assumed. For each tolerance there is a time beyond which the error is smaller than that tolerance for almost every time. Only the spatial means must lie in the specified class. The conclusion concerns convergence. A rate and uniqueness of the evolution are separate questions.

\subsection*{Why several spatial points?}

Even the convex function \(f(v,w)=(v+w)^{2}/2\) illustrates the difficulty. Its diffusion term in one spatial direction involves the product
\[
(\xi +\eta )(d_{1}\xi +d_{2}\eta ).
\]

If \(d_{1}<d_{2}\), take \(\xi =1\) and \(\eta =-a\) with \(d_{1}/d_{2}<a<1\). The product is negative. Thus convexity alone cannot give the desired sign for a coupled concentration test.

Now evaluate \(v\) at \(x\) and \(w\) at an independently integrated point \(y\). Differentiation in \(x\) sees only \(v\), and differentiation in \(y\) sees only \(w\). The two diagonal terms have the desired sign. At a spatially constant profile the new integral has exactly the old value. This last observation matters because entropy dissipation brings us close to constant profiles.

The actual construction assigns one point to each group of missing species that can sustain itself through reactions with a single missing reactant. A point still carries all the local concentrations. At fixed auxiliary scale only one group coordinate of the selector varies in that slot. There are still mixed terms involving local donors and the scale. Section 10 controls them by the square-root gradient energy. The product integral follows from the single-point identity by Fubini and the ordinary product rule.

\subsection*{A boundary equilibrium to keep in mind}

Consider six species in the order \(\mathsf{R},\mathsf{X}_{1},\mathsf{X}_{2},\mathsf{Y},\mathsf{B},\mathsf{C}\). Give every arrow rate constant one.
\[
\begin{gathered}
\mathsf R+\mathsf X_1\rightleftharpoons\mathsf R+\mathsf X_2,\qquad \mathsf X_1+\mathsf Y\rightleftharpoons\mathsf B\rightleftharpoons 2\mathsf X_1,\\[2pt]
\mathsf R+\mathsf C\rightleftharpoons2\mathsf C,\qquad\mathsf R+2\mathsf X_1\rightleftharpoons3\mathsf X_1.
\end{gathered}
\]

The all-ones vector balances each reversible pair. The weight vector \((1,1,1,1,2,1)\) is conserved. In fact, for any invariant the first pair equates the weights of \(\mathsf{X}_{1}\) and \(\mathsf{X}_{2}\), the middle chain forces \(\mathsf{Y}\) to have that same weight and \(\mathsf{B}\) twice it, and the last two pairs equate \(\mathsf{C}\) and \(\mathsf{X}_{1}\) to \(\mathsf{R}\). Thus \((7,0,0,0,0,0)\) lies in the same class as the all-ones vector. Every rate vanishes there.

The last pair is important. Without it the quantity \(\mathsf{X}_{1}+\mathsf{X}_{2}+\mathsf{Y}+2\mathsf{B}\) would be conserved independently, and the proposed boundary state could never share a class with strictly positive data. We will return to this example in \S\S~2, 4 and 9.

\subsection*{How exclusion of the boundary works}

Suppose a sequence of late profiles approaches a face on which some species are absent. We construct a cost \(C_{\delta }\) that is zero on that face and negative just inside it. The key estimate \eqref{eq:2} limits how much the cost can increase. Its right side is the remaining entropy dissipation multiplied by a factor of order \(1+|\log \delta |\).

There are two ways to return close to the face. A trajectory that stays nearby starts at a positive profile, where choosing \(\delta \) small produces a gap of order \(|\log \delta |\). A trajectory that leaves must cross an intermediate level on its way back, where a fixed \(\delta \) already gives a gap. After division by \(1+|\log \delta |\), either return requires more dissipation than remains. One can read \S 11 immediately after \eqref{eq:2} to see this argument before constructing the cost.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\renewcommand{\arraystretch}{1.22}\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.16\linewidth}>{\raggedright\arraybackslash}p{.38\linewidth}>{\raggedright\arraybackslash}X@{}}\toprule
\textbf{Sections} & \textbf{Question} & \textbf{What the next step uses}\\\midrule
2--3 & Which species can disappear together? & A partition into groups and donors, and slopes that agree exactly when competing products are comparable.\\
4--6 & How can a donor affect a group sampled elsewhere? & Capped contributions with the correct mean, and a bound on the cost of delivery to the actual receiving species.\\
7--9 & Which reactions escape the averaged comparison? & A correction evaluated at one point, followed by a sign estimate for each connected component of the reaction graph.\\
10--11 & Can the cost be used on a rough solution? & An admissible integrated inequality and the contradiction described above.\\
\bottomrule\end{tabularx}\end{minipage}\par\medskip

\textbf{Formal verification.} Appendix~A states the hypotheses and conclusion of the Lean theorem and explains the Sobolev convention. The proof below can be read independently.

\subsection*{From entropy dissipation to a boundary problem}

Use the renormalized identity, conservation laws and integrated entropy inequality of \cite[Theorem~2.1]{r4}. More explicitly, for smooth functions \(f\) with compactly supported concentration gradient the time derivative of \(\langle f(u)\rangle \) is
\begin{equation}\label{eq:1}
\big\langle Df\cdot R-\sum_k D^2 f[\partial_k u,\diag(d)\,\partial_k u]\big\rangle,
\end{equation}
where \(k\) indexes space directions. Every linear reaction invariant is conserved in mean. For clarity, conservation of even a signed invariant \(v\) follows directly by testing \((v\cdot u)\chi (w\cdot u/H)\) with the compact cutoff used below. The reaction vanishes and the Hessian error is bounded by \(CF\) on the shell \(w\cdot u\ge H\), so its time integral tends to zero by dominated convergence. Put \(a_{\alpha }=(u/q)^{\alpha }\), with coordinatewise division, and
\[
\begin{gathered}
D=\sum_{\alpha\to\beta}kq^\alpha\big[a_\alpha\log(a_\alpha/a_\beta)-a_\alpha+a_\beta\big],\\[2pt]
F=\sum_i\big\langle|\nabla\sqrt{u_i}|^2\big\rangle,\qquad B=F+\langle D\rangle.
\end{gathered}
\]

Use lower semicontinuous values at zero. The entropy \(\langle \sum _{i}(u_{i}\log (u_{i}/q_{i})-u_{i}+q_{i})\rangle \) has a nonincreasing representative and \(\int _{0}^{\infty }B<\infty \). These are the only solution facts needed beyond the chain identity and its initial trace.

Here is a direct construction of \(q\). Fix any positive balanced reference \(r\). Minimize \(\sum _{i}(r_{i}\exp h_{i}-m_{i}(0)h_{i})\) over the closed subspace of reaction invariants \(h\). For \(a=r_{i}\) and \(b=m_{i}(0)\) positive, the tangent to \(a\exp x\) at \(\log (2b/a)\) for \(x\ge 0\) and positivity for \(x<0\) give
\[
b|x|\le a\exp x-bx+|2b(1-\log (2b/a))|.
\]

Thus the zero sublevel relative to the value at \(h=0\) lies in a compact box. At a minimum, differentiating along each invariant gives precisely conservation in mean for \(q_{i}=r_{i}\exp h_{i}\). The multiplier \(\exp (h\cdot \alpha )\) agrees across every edge, so \(q\) is balanced. Any positive \(z\) in the class with edge equalities relative to \(q\) has \(\log (z/q)\) invariant and hence \(\sum _{i}\log (z_{i}/q_{i})(z_{i}-q_{i})=0\). Each term is nonnegative, vanishing only at equality. A positive zero of \(R\) satisfies these edge equalities by the identity \(\log (z/q)\cdot R(z)=-D(z)\) and the root bound below.

The directed terms control \((\sqrt{a_{\alpha }}-\sqrt{a_{\beta }})^{2}\) and, when \(a_{\alpha }/a_{\beta }\) is large, \(a_{\alpha }\log (a_{\alpha }/a_{\beta })\). Each edge belongs to a directed cycle by positive balanced reference fluxes. Call a connected component of the undirected reaction graph a linkage. In each linkage subtracting any common constant from all \(a_{\alpha }\) leaves the field unchanged. Indeed with \(J=kq^{\alpha }\) and any observable \(y\) on complexes, balance gives \(\sum Ja_{\alpha }(y_{\beta }-y_{\alpha })=\sum Jy_{\beta }(a_{\alpha }-a_{\beta })\) on the linkage. By Cauchy--Schwarz its square is at most \(4MD\sum Jy_{\beta }^{2}\) for \(M\) the maximal activity in the linkage. Taking coordinate observables gives \(|R|\le C\sqrt{D}\) on bounded boxes. All constants below are allowed to depend on the fixed network, domain and local compact boxes.

Section 11 will use positivity at a single regular time chosen before the cap \(\delta \).

\begin{proposition}[Positivity at finite times]
Every component is positive almost everywhere in space for almost every positive time.
\end{proposition}

\begin{proof}
For each coordinate \(b\) take \(\varphi _{\delta }(b)=\delta /(b+\delta )\) multiplied by \(\chi ^{2}\), where \(\chi \) is a smooth cutoff of \((w\cdot u)/H\) equal to one below one and zero above two. Extend the product smoothly with compact support off the nonnegative cone for each fixed \(H,\delta >0\). Conservation eliminates the reaction on \(\chi \). On its support the own factor \(b\) in each loss gives \(\varphi '_{\delta }R_{b}\le C_{H}\delta b/(b+\delta )^{2}\). The last ratio is bounded by one and tends to zero even at \(b=0\).

For clarity write \(a=b+\delta ,z=\chi ,d\) the diffusivity of \(b,\xi \) a spatial derivative of the state vector, \(\eta \) the same derivative multiplied componentwise by diffusivities, and \(\beta \) the component of \(\xi \) corresponding to \(b\). Write \(A=D\chi \xi ,B=D\chi \eta ,h=D^{2}\chi (\xi ,\eta )\). The product rule and the identities \(\varphi '=-\varphi /a\) and \(\varphi ''=2\varphi /a^{2}\) give
\[
-D^{2}(\chi ^{2}\varphi _{\delta })(\xi ,\eta )=\varphi _{\delta }[-2AB-2zh+2z\beta (dA+B)/a-2dz^{2}\beta ^{2}/a^{2}].
\]

Completing the square in \(\beta \) gives
\[
\begin{gathered}
-D^{2}(\chi ^{2}\varphi _{\delta })(\xi ,\eta )=\varphi _{\delta }[(dA-B)^{2}/(2d)-(2dz\beta /a-dA-B)^{2}/(2d)-2zh]\\[2pt]
\le dA^{2}+B^{2}/d+2|zh|.
\end{gathered}
\]

On the derivative support \(H\le w\cdot u\le 2H\), Cauchy--Schwarz gives
\[
|w\cdot \xi |^{2}=|2\sum _{i}w_{i}\sqrt{u_{i}}\partial \sqrt{u_{i}}|^{2}\le 4(w\cdot u)\sum _{i}w_{i}|\partial \sqrt{u_{i}}|^{2}.
\]

The same bound holds up to a fixed factor for \(\eta \). Dividing by \(H^{2}\) in \(A^{2},B^{2}\) and \(|h|\) therefore leaves \(O(\sum _{i}|\nabla \sqrt{u_{i}}|^{2}/H)\). At fixed \(H\) take \(\delta \) down to zero on a finite interval. Dominated convergence removes the upper reaction error and initial term. The weighted measure of \(\{b=0\}\) at the endpoint is at most \(C\int F/H\). Let \(H\) tend to infinity along a sequence. This proves positivity of every component almost everywhere at almost every finite time.
\end{proof}

We next pass from times of small dissipation to the times at which a given sequence was sampled.

\begin{proposition}[Compactness on the regular tail]
Every sequence of regular times tending to infinity has a subsequence converging in \(L^{1}\) to a constant profile in the mean class with equal activities across every edge.
\end{proposition}

\begin{proof}
Take any sequence of regular times tending to infinity. In each following unit window pick a regular time with \(B\) tending to zero, possible by integrability. At those good times Poincar\'e for roots and bounded mass give subsequential convergence in \(L^{1}\) to a constant \(z\) in the mean class. Take a subsequence of the means converging to \(z\) in the compact conserved box. With \(a=\langle \sqrt{u_{i}}\rangle \) the root variance \(V=\langle u_{i}\rangle -a^{2}\) tends to zero. For every \(t>0\) one has \(t\langle |u_{i}-z_{i}|\rangle \le (1+t)V+t^{2}a^{2}+t|a^{2}-z_{i}|\) by expanding around \(a\) and completing a square. Pass to the limit and then let \(t\) decrease to zero.

At each good time take one positive sample where \(D+\sum _{i}|u_{i}-z_{i}|\) is at most its mean. These samples approach \(z\) and the weighted sum of squared differences of activity roots is bounded by \(D\) there. Continuity of that sum gives \(a_{\alpha }=a_{\beta }\) along every edge at \(z\), including on the boundary.

One fixed cutoff transfers this conclusion back to the original times. Put \(U=w\cdot u\) and \(M=\langle U\rangle =w\cdot z\). Fix \(H>2M\) and use the earlier cutoff with \(0\le \chi \le 1\). Write \(V=U\chi (U/H)\), and for each \(i\) write \(b=w_{i}u_{i}\) and \(v=b\chi (U/H)\). Each of \(V,v\) and \(v^{2}\) is a smooth compact concentration test. By \eqref{eq:1} the absolute derivative of its spatial average is bounded by \(C_{H}(F+\sqrt{\langle D\rangle})\) since on the support all coordinates are bounded. Thus its oscillation on the unit window tends to zero by Cauchy--Schwarz. At the good times \(|v-b|\le 2|U-M|\) since any discrepancy requires \(U>H\). The same bound applies to \(V-U\). Since \(|v^{2}-q_{0}^{2}|\le 3H|v-q_{0}|\), this gives limits \(M,q_{0}=w_{i}z_{i}\) and \(q_{0}^{2}\) respectively. The same limits hold at the original times on that subsequence.

There is no need to transfer entropy convergence. Pointwise \(|b-v|\le U-V\), and for every \(\varepsilon >0\),
\[
\varepsilon \langle |b-q_{0}|\rangle \le \varepsilon (M-\langle V\rangle )+\langle v^{2}\rangle -2q_{0}\langle v\rangle +q_{0}^{2}+\varepsilon ^{2}/4.
\]

Indeed apply the triangle inequality and square \(|v-q_{0}|-\varepsilon /2\). Taking the upper limit and then \(\varepsilon \) down to zero gives \(L^{1}\) convergence of each uncut coordinate since \(w_{i}>0\).

This proves subsequential compactness on the entire regular tail with constant limits satisfying all edge equalities. In particular \(\Vert u-m\Vert _{1}\to 0\) there. The averages of \(u_{i}\chi (U/H)\) have continuous representatives with vanishing error relative to \(m\), by the same subsequence argument. Take one full-measure set of regular times for all the tests, using countable parameter sequences and Lebesgue points.
\end{proof}

\subsection*{The remaining estimate}

Any positive cluster point equals \(q\) by the edge equalities and mean class. If there is a boundary point in the compact cluster set, choose an inclusion-minimal support within that set. Such a support is proper, even if \(q\) is also a cluster point. Call the coordinates in that support residents \(r\) and the others missing. Let \(\sigma \) denote the sum of physical missing inputs and \(s=\langle \sigma \rangle \). At cluster points with \(s=0\) all residents are uniformly positive by minimality and compactness. Therefore at late times with small \(s\) the means are in a fixed positive resident box. Work in a slightly larger compact positive box at physical samples with \(\sigma \) small. All reaction coefficients contributed by resident factors have positive upper and lower bounds and bounded derivatives there. At the limiting face no reaction joins a missing-free complex to one involving a missing species, by the edge equalities.

\begin{proposition}[Boundary estimate]\label{barrier}
For a minimal boundary support as above there are constants \(C\) and \(\delta _{0}>0\) and a bounded cost \(C_{\delta }\) for each \(0<\delta \le \delta _{0}\). On every sufficiently late interval \([a,b]\) with regular endpoints on which the mean stays in the small-\(s\) region,
\begin{equation}\label{eq:2}
C_\delta(b)-C_\delta(a)\le C(1+|\log\delta|)\int_a^b B(\tau)\,d\tau.
\end{equation}

On constant cluster profiles the cost is zero at the face and strictly negative for sufficiently small positive \(s\). At each sufficiently late positive regular slice near the face, the lower limit of \(-C_{\delta }/(1+|\log \delta |)\) as \(\delta \) tends to zero is bounded below by a fixed positive constant.
\end{proposition}
The integrated bound is proved at the end of \S10. Section~11 establishes the two endpoint properties and finishes the proof of Theorem~\ref{main}.

\Needspace{15\baselineskip}\subsection*{A guide to the notation}The following symbols recur throughout the proof.\par

\par\medskip\noindent\begin{minipage}{\linewidth}\small\renewcommand{\arraystretch}{1.22}\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}p{.53\linewidth}>{\raggedright\arraybackslash}X@{}}\toprule
\textbf{Symbols} & \textbf{Meaning} & \textbf{Where to look}\\\midrule
\(\tau ,d_{i}\) & Physical time and diffusivity of species \(i\) & \S\S~1, 10\\
\(D,F,B\) & Local reaction dissipation, spatial gradient energy and their combined budget & \S 1\\
\(\sigma ,s,t\) & Missing mass at a point, its spatial mean and the sum of selected member values & \S\S~1, 4, 8\\
\(r,b_{i},X_{g}\) & Resident vector, donor concentration and group total & \S 2\\
\(\Lambda ,L_{i}\) & Terminal yields and the local lengths used to cap contributions & \S\S~2, 4\\
\(G,g,H,V\) & Concave selector, its gradient, averaged numerator and outer scalar & \S\S~3--5\\
\(U,C_{\delta }\) & One-point correction and full cost & \S 4\\
\(Q,J\) & Exchange dissipation and discrepancy of the joint sample & \S\S~6, 8\\
\bottomrule\end{tabularx}\end{minipage}\par\medskip

Some calculations use local symbols. In particular \(H\) in the cutoff of \S 1 is used only in that section, before the numerator \(H\) appears. The height \(H(x)\) in \S 9.2 is a function on vertices. In \S 6 the ratio \(r_{i}=b_{i}/L_{i}\) is local to the donor calculation.

\section{Which missing species must be treated together?}

We construct the groups and prove two bounds. At small dissipation a rescaled member represents its group total by \eqref{eq:3}, while each donor satisfies the smaller bound \eqref{eq:4}.

\begin{proposition}[Reduction to terminal groups]
For a minimal boundary support, the missing labels can be partitioned into terminal groups and donors so that each donor admits a finite production tree with terminal leaves. On the resident box, for sufficiently small \(\sigma \), every marked concentration is at most \(CD\). The member and donor estimates \eqref{eq:3} and \eqref{eq:4} hold uniformly there.
\end{proposition}
\begin{proof}

Project complexes onto missing coordinates, coalescing equal vertices but retaining all rates. Call degree-one vertices singletons, and degree at least two high. A singleton always produces at least one missing molecule. Pick a minimal nonempty set of missing labels such that each singleton departure from one of them produces at least one member of that set. Repeat on disjoint subsets of the remaining labels until impossible. At least the full set works initially. Call the chosen sets terminal groups. For each such departure designate one product in its group. The designated transfers give an irreducible finite Markov chain, since a proper sink would contradict minimality. A singleton group is allowed.

The other products are extras. Call the remaining missing labels donors and write \(b_{i}\) for their values. Every donor has a finite production tree with terminal leaves. Indeed, starting with the terminals, adjoin any label having some departure whose children are all already included. A nonempty remainder would contradict the stopping rule.

\textbf{Example continued.} Erase \(\mathsf{R}\) from the complexes in the six-species example. The first pair gives \(\mathsf{X}_{1}\rightleftharpoons \mathsf{X}_{2}\). The departures from \(\mathsf{B}\) give \(\mathsf{X}_{1}+\mathsf{Y}\) and \(2\mathsf{X}_{1}\), while \(\mathsf{C}\) can produce \(2\mathsf{C}\). The last pair gives \(2\mathsf{X}_{1}\rightleftharpoons 3\mathsf{X}_{1}\) and adds no singleton departure. The three terminal groups are \(\{\mathsf{X}_{1},\mathsf{X}_{2}\},\{\mathsf{Y}\}\) and \(\{\mathsf{C}\}\). The singleton \(\mathsf{Y}\) has no departure, so the defining condition holds vacuously. The only donor is \(\mathsf{B}\). Its two possible terminal count vectors are \((1,1,0)\) and \((2,0,0)\). The extra \(\mathsf{C}\) produced from \(\mathsf{C}\) will distinguish the third group from the first two.

Write \(X_{g}\) for a group total, \(\pi _{i}(r)\) for the stationary probability of member \(i\) in its designated chain, and \(y_{i}=u_{i}/\pi _{i}\). These probabilities are smooth, bounded below, with bounded derivatives by the finite stationary system on the compact box. On the donors, singleton departures from donors give a field \(Ab\) with \(A\) Metzler (nonnegative off-diagonal) and terminal output \(Tb\) in group totals. Matrix columns are sources. The supports of off-diagonal and output entries are fixed.

For each edge the two missing monomials are bounded by constant multiples of each other plus \(CD\). This follows from the root inequalities and the resident bounds. Mark each group with extras as controlled. Along a designated transfer \(i\to j\) one has \(u_{i}\le C(u_{j}+D)\), strengthened to \(u_{i}\le C(\sigma u_{j}+D)\) at an extra departure. Following paths and absorbing for small \(\sigma \) gives \(u_{i}\le CD\) throughout that group. In the directed donor graph mark every strongly connected block with an internal product accompanied by another missing molecule, including an internal self-product of this kind. The same argument applies. Propagate control backwards along any donor singleton output to a controlled species. Every marked concentration is \(O(D)\).

For every member,
\begin{equation}\label{eq:3}
|\sqrt{y_{i}}-\sqrt{X_{g}}|\le C\sqrt{D}.
\end{equation}

This is immediate for controlled groups. Every departure from an uncontrolled group singleton is unary and internal. No arrow from outside the group can end at one of its singletons, since the required return path could not leave the group. Internal transfers between different members are allowed. Their designated drift is a sum of complete original linkage drifts, bounded by \(C\sqrt{X_{g}D}\). The stationary system has uniformly bounded inverse on the zero-sum subspace. Hence \(|u_{i}-\pi _{i}X_{g}|\le C\sqrt{X_{g}D}\), which gives \eqref{eq:3}.

In every uncontrolled donor block internal transitions are unary. There is a genuine exit by the tree property, so the block has nonpositive column sums and at least one strictly negative sum. The leakage argument below gives a nonnegative inverse for the negative block matrix. No uncontrolled donor feeds a controlled species. Any finite completed tree from an uncontrolled donor has degree at least two, since a unary path to an uncontrolled terminal is impossible. It follows that
\begin{equation}\label{eq:4}
b_{i}\le C(\sigma ^{2}+D),\qquad b_{i}\le C(\sigma y_{j}+D)
\end{equation}
for every \(j\) in a group reachable from \(i\). On the chosen path from an uncontrolled donor to an uncontrolled group, at least one departure must have an extra missing factor. Carry that factor \(\sigma \) through the finitely many inequalities along the path. Apply \eqref{eq:3} at the end and use \(\sigma \le 1\). The terminal bound \(y_{j}\le C\sigma \) also gives the first inequality. Controlled donors already satisfy the stronger bound.
\end{proof}

\subsection*{A smooth linear comparison}

An internal departure that also produces an extra molecule can prevent a donor block from losing mass. We introduce a diagonal loss only where needed to invert the block. We retain the subtracted term in the physical equation and show that a block where the shift activates supplies a compensating lower bound growing linearly with \(n\).

\begin{proposition}[Shifted donor matrix]
On the compact resident box there is a smooth nonnegative diagonal shift supported on controlled donor blocks for which the inverse \(N=(-A')^{-1}\) exists and is nonnegative. The positive entries of \(N\) and \(\Lambda \) have uniform positive lower bounds. For each prescribed finite list of paths the shift can be chosen so that \eqref{eq:5} holds with one \(\rho >0\) for all nonnegative leaf prices.
\end{proposition}
\begin{proof}

Here is a finite construction avoiding spectral perturbation. Work in each controlled irreducible donor block with diagonal submatrix \(A_{0}\). Choose a fixed \(\gamma _{0}\) so large that \(P=I+A_{0}/\gamma _{0}\) is nonnegative on the compact resident box. All column sums are bounded above by \(K\). Define rows \(r_{0}=1,r_{m+1}=r_{m}P\). For an integer \(n\) to be chosen let
\[
L=\sum _{m=0}^{n}r_{m},\qquad k_{i}=r_{n+1,i}\theta (4r_{n+1,i}-1)/L_{i},
\]
where \(\theta \) is a smooth transition from 0 to 1 on \([0,1]\), constant outside. Take \(\kappa _{i}=\gamma _{0}k_{i}\) within this block and zero on uncontrolled blocks. Put \(\mathcal D(v)=v(I+\diag k-P)\). Since \(r_{m+1}\le Kr_{m}\) by induction, \(0\le k_{i}\le K\) independently of \(n\). Also
\[
\mathcal D(L)_{i}=1-r_{n+1,i}(1-\theta (4r_{n+1,i}-1))\in [1/2,1].
\]

This gives the inverse minimum principle. If \(\mathcal D(v)\ge 0\) and \(a=\min _{i}v_{i}/L_{i}<0\), then \(w=v-aL\ge 0\) has a zero entry where \(\mathcal D(w)\le 0\), contradicting \(\mathcal D(w)>0\). Applying this also to the negative of a kernel element gives invertibility. The construction is smooth, including where \(k_{i}\) vanishes. Every principal restriction retains a strictly positive supersolution by restricting \(L\). For uncontrolled blocks use the leaky matrix argument below. In the full block triangular system set
\[
A'=A-\diag \kappa ,\qquad N=(-A')^{-1},\qquad \Lambda =TN.
\]

The actual extra donor field \(\kappa _{i}b_{i}\) is retained. Block substitution gives a nonnegative inverse. For a nonnegative source row \(f\) with \(v(-A')=f,\) a positive \(f_{j}\) gives \(v_{j}\ge cf_{j}\). Each off-diagonal step \(i\to j\) gives \(v_{i}\ge cv_{j}\) with a positive constant independent of \(n\), by the bounded diagonals and uniform positive edge rates. On the set of indices unable to reach the source support the restricted system has zero right hand side and is invertible. Thus \(N\) and \(\Lambda \) have exactly the indicated reachability supports and their positive entries have uniform lower bounds. At fixed \(n\) their derivatives are bounded on the resident box. If there are no donors, omit the corresponding matrices and sums.

We record a stronger estimate for any controlled block with some \(k_{i}>0\). Let \(M_{j}\) be the sum of entries of \(r_{j}\). Then \(M_{a+b}\le M_{a}M_{b}\) by positivity. Since \(M_{n+1}>1/4,M_{j}+M_{n+1-j}\ge 1\) for \(1\le j\le n\), so \(\sum _{i}L_{i}\ge n/2\). Whenever \(w\ge 0\) and \(\mathcal D(w)\ge -a\) for \(a\ge 0\), each positive edge \(P_{ji}\) gives \(P_{ji}w_{j}\le (1+K)w_{i}+a\). Along fixed paths this yields \(w_{j}\le C(w_{i}+a)\) for all \(i,j\) uniformly in \(n\). Applied to \(L\) with \(a=0\) it gives \(L_{i}\ge cn\) throughout the block.

Now let \(\mathcal D(v)=f\ge 0\), take \(a=\min _{i}v_{i}/L_{i}\ge 0\) and \(w=v-aL\). Since \(\mathcal D(w)\ge -a\) and \(w\) has a zero, \(w_{j}\le Ca\) throughout. Consequently \(f_{j}\le (1+K)w_{j}+a\le C'a\), and \(v_{i}\ge cnf_{j}\) for every \(i,j\). This is the amplification estimate.

For uncontrolled donors, \textbf{all} distinct terminal yields form a finite list. A repeated donor on a branch encloses only unary transitions within its block. Erasing the loop preserves the entire yield. Reduced depth and branching are bounded. This convex representation can be obtained by finite linear algebra. At fixed residents divide each singleton rate in a block by the total departure rate of its source. Let \(P\) be the internal unary transition matrix and \(E\) the matrix of exit probabilities, with one row per exit arrow and sources in columns. Include unary self arrows in \(P\). Each column of the stacked matrix sums to one. Every state has an internal path to a deficient column of \(P\). If a row \(z\) satisfies \(z(I-P)\ge 0\) then \(z\ge 0\). Indeed a negative minimum would force equality of all successors with that minimum and column sum one. Propagating to a deficient column gives a contradiction. Apply this also to \(-z\) in the kernel to obtain invertibility, then to rows of the inverse to obtain its nonnegativity.

Thus \(W=E(I-P)^{-1}\) is nonnegative with column sums one and satisfies \(W=E+WP\). Each possible exit has a positive share bounded below by the product along one fixed witnessing path, uniformly on the resident box. Process the acyclic graph of blocks in reverse topological order. For each exit combine the already constructed convex lists of its children by taking products of their weights and adding their terminal yields. Mix these lists by \(W\). This realizes all possible yields with positive shares, and the first-departure equations show the resulting mean is \(\Lambda _{i}\) by uniqueness on the forward-closed uncontrolled subsystem. Stopping directly at high vertices gives the same finite computation for the trace in \S 9.2. No process indexed by continuous time is needed.

For other donors we need a one-sided statement. For any nonnegative vector of leaf prices \(p\) put \(V_{i}=p\cdot \Lambda _{i}\) and let \(m_{i}\) be the minimum cost of a complete tree from \(i\). Terminals have both values equal to their group price. The minimum uses only finitely many trees independent of \(p\). By the finite-product well-quasi-order on nonnegative integer vectors, every attainable yield dominates a componentwise minimal one and the set of minimal yields is finite. Fix one realizing tree for each. This statement about minima is weaker than finiteness of all yields, which was proved separately for uncontrolled donors. The minimum satisfies \(m_{i}=\min _{\mathrm{departures}}\sum _{\mathrm{children}}m_{j}\).

Prescribe any fixed finite list of paths before choosing \(n\). We require unary paths to first high or terminal hits and paths to each reachable donor, including all suffixes. Complete siblings minimally. At the final step one may either complete all children minimally or leave one donor \(j\) open at \(V_{j}\). If \(U_{i}\) is the resulting prescribed price, we assert
\begin{equation}\label{eq:5}
V_{i}\ge m_{i},\qquad V_{i}\ge m_{i}+\rho (U_{i}-m_{i})
\end{equation}
for one uniform \(\rho >0\). The finite paths to first hits may be chosen simple. Let \(P_{i}\) be the sum of prices of distinct reachable terminal groups. Completed portions and minima are \(\le C_{*}P_{i}\) with \(C_{*}\) fixed before \(n\).

For any group reachable from a block, the corresponding row \(\lambda \) of \(\Lambda \) on that block satisfies \(\mathcal D(\lambda )=f\ge 0\), where \(f\) includes direct and downstream outputs divided by \(\gamma _{0}\). Some \(f_{j}\) is uniformly positive independently of \(n\) by the path estimate above. Thus on a block with any shift, \(V_{i}\ge cnP_{i}\). Take \(n\) so large that this exceeds \(2C_{*}P_{i}\) whenever \(P_{i}>0\). At that fixed \(n\) an open leaf costs at most \(C_{n}P_{i}\) by support inclusion and compactness, proving \eqref{eq:5} on those blocks. When \(P_{i}=0\) all prescribed prices vanish. Put all blocks with any shift into \(K\) in the next argument.

Here is a direct proof on the unshifted set \(I\). Write \(O_{e}(v)\) for the sum of terminal prices and donor values \(v\) for all the children of departure \(e\), with multiplicities. The normalized departure probabilities give \(V_{i}=EO_{e}(V)\) for \(i\in I\). Take positive lengths \(L\) with \(A'^{T}L<0\), for example the transpose of the row of column sums of \(N\). On \(I\) the expected total donor length after a departure is strictly below \(L_{i}\). If \(a=\min _{i}(V_{i}-m_{i})/L_{i}<0\), its minimizing index belongs to \(I\). Every offer at that index satisfies
\[
O_{e}(V)\ge m_{i}+a\sum _{\text{donor children }j}L_{j}.
\]

Averaging gives \(V_{i}>m_{i}+aL_{i}\), impossible. Thus \(V\ge m\). Each prescribed departure contributes at least its probability times \(O_{e}(V)-m_{i}\) to the surplus. This difference contains \(O_{e}(m)-m_{i}\ge 0\) as well as the surplus of the designated child.

For explicit constants take \(A\ge 1\) bounding \(O_{e}(m)/P_{i}\) for all relevant departures with \(P_{i}>0\). Take the horizon large enough for \(V_{i}\ge m_{i}+P_{i}\) on shifted blocks. Fix \(C\ge 0\) with \(V_{i}\le CP_{i}\) after that choice. A path of length \(p\le L_{\mathrm{max}}\) costs at most \((pA+C)P_{i}\) since reachable group sets shrink along paths. Hence \(\beta =1/[2(L_{\mathrm{max}}A+C+1)]\) works on shifted blocks. If \(\alpha \in (0,1]\) is a uniform lower bound for positive departure probabilities on unshifted blocks, induction on the path length gives \eqref{eq:5} with \(\rho =\beta \alpha ^{L_{\mathrm{max}}}\), including repeated labels and an open final donor. No minima are differentiated.
\end{proof}

\section{A concave scalar with exact equalities}

The slope attached to a group will be called its price. If two ways of producing terminal molecules have comparable monomials, even a small error in their price difference can have the wrong sign. We therefore ask for exact agreement over a whole range of ratios.

The slope of the selector must assign equal prices to monomials whose ratio lies within a prescribed range.

\begin{theorem}[Selector]
Given a finite set of integral comparison vectors in dimension \(d\) and \(B_{0}>0\), there exists a symmetric concave \(G\) near the origin of the positive orthant, \(C^{1}\) with locally Lipschitz gradient, whose gradient \(g=\nabla G\) satisfies, for every listed vector \(v\) (with the Hessian estimate understood almost everywhere),
\begin{equation}\label{eq:6}
\begin{gathered}
|g_{i}+\log x_{i}|\le C,\qquad |G_{ij}|\le C/\max (x_{i},x_{j}),\\[2pt]
v\cdot g>0\qquad \Rightarrow \qquad v\cdot (-\log x)>B_{0}.
\end{gathered}
\end{equation}
\end{theorem}

Applying \eqref{eq:6} to \(v\) and \(-v\) gives the required equality. If \(|v\cdot (-\log x)|\le B_{0}\), then \(v\cdot g=0\). For example, the counts \((1,1,0)\) and \((2,0,0)\) have difference \((-1,1,0)\). Their prices agree whenever the first two inputs have \(\log \) ratio of magnitude at most \(B_{0}\).

\begin{proof}
Include negatives, permutations and coordinate differences in the finite list. Take \(x_{1}\ge \dots \ge x_{d},u_{i}=-\log x_{i}/L\), with \(L\) large. We first specify ordered nominal numbers \(a_{i}\) approximating \(u_{i}\) within a constant. We require, for all listed \(v\) and all integers \(n\),
\[
a\cdot v>n\Rightarrow u\cdot v>n+\gamma ,\qquad a\cdot v<n\Rightarrow u\cdot v<n-\gamma
\]
for a fixed \(\gamma >0\). Using all integers allows translation of an entire suffix by one.

Construct a tree of choices by backward induction on prefix length. At any fixed nominal prefix we require validity for true prefixes in an open neighborhood, with remaining tail ordered and starting at least at the last true coordinate. No ordering within the true prefix is required for this auxiliary assertion. At full length use less than half the minimum positive distance to a distinct integer over the finite list. At a node let \(b\) be the last nominal coordinate, zero at the root. Every candidate \(c\) in \([b,b+1]\) admits by induction a continuation valid on a neighborhood of the old prefix times an open interval about \(c\). At \(b+1\) take the translated continuation at \(b\), translating the new coordinate together with its tail. Shrink intervals to radius \(<1/4\), with closures inside the admitted neighborhoods. Require the first switch at every successive first-child node beneath \(c\) to be above the interval'\(s\) upper endpoint. This is possible since those finitely many switches have already been chosen strictly above \(c\).

We can choose a finite chain of centers, with switches strictly between them and inside both adjacent neighborhoods, without any continuity of the radii. Indeed write \(r(c)>0\) for the shortened radius. A step from \(a\) to \(b>a\) is possible if \(b-r(b)<a+r(a)\). The two intervals then overlap strictly between the centers. Let \(\zeta \) be the supremum of the centers reachable from the left endpoint by finitely many steps. A reachable center above \(\zeta -r(\zeta )\) makes \(\zeta \) reachable. If \(\zeta \) were short of the right endpoint another step of length less than \(r(\zeta )\) would be possible. Hence the chain reaches the right endpoint. Give each switch a small closed band in the overlap. Shrink the old prefix neighborhood to accommodate every selected continuation and an initial segment just below the first center. Repeat by integer translations of the suffix, identifying the continuation at the join. Take the minimum of the finitely many margins. Up to translation there are finitely many local types, with positive lower bounds on center and switch spacings, band widths and first-descendant gaps.

Here is a deterministic recursion for the price. At a node with inherited nominal level \(b\), let \(c_{k}\) denote the increment of center \(k\) above \(b\), so \(c_{0}=0\). Let \(\theta _{k}\) be the absolute switch between \(k\) and \(k+1,E_{k}=\exp (-L\theta _{k}),Y=\sum _{i\ge j}x_{i}\). Put \(A_{k}=c_{k}Y+R_{k}\) where \(R_{k}\) is the child value for the remaining coordinates after choosing \(k\), zero past the last coordinate. Increments multiply the entire remaining mass, so each leaf accumulates the intended nominal price on each coordinate. Choose \(L\) large enough that \(E_{k+1}\le E_{k}/4\), and nine times the first child scale is at most \(E_{k}\). Given lower and upper bounds \(l,u\) on consecutive center gaps, also impose \(9E_{k+1}u<2E_{k}l\).

Write \(S\) for a smooth increasing transition from zero to one on \([0,1]\), extended constantly, \(J(t)=\int _{0}^{t}S\), and \(m=1+J(1)\). For \(E>F>0\) set
\[
\blend (a,b,E,F)=a+mE-(E-F)J((a-b)/(E-F)+2).
\]

This equals \(a+mE\) if \(a+2E\le b+2F\) and \(b+mF\) if \(b+F\le a+E\). Its partials in \(a,b\) are \(1-S\) and \(S\) at the displayed argument. Its graph lies below both \(a+mE\) and \(b+mF\) and above \(\min (a+E,b+F)\). The node value is the infimum over \(k\) of \(\blend (A_{k},A_{k+1},E_{k},E_{k+1})\). By induction \(0\le R_{k}\le E_{k}/4\). Indeed the node value lies between zero and \(9E_{0}/4\) by the lower bound and comparison with the first candidate. The descendant scale condition propagates the bound. Concavity follows from the supporting planes of the blends and the children.

Write \(\Delta _{k}=c_{k+1}-c_{k}\). For any \(\lambda \in [1,2]\) the difference between \(A_{k+1}+\lambda E_{k+1}\) and \(A_{k}+\lambda E_{k}\) lies in
\[
[\Delta _{k}Y-9E_{k}/4,\Delta _{k}Y-E_{k}/2].
\]

Take the first \(k\) with \(\Delta _{k}Y\ge E_{k}/2\). Every earlier difference is strictly negative, and every later difference is strictly positive by the scale separation. Thus the earlier and later pairs reduce to single endpoint values, and the \(\blend \) at \(k\) attains the infimum. This argument needs only strict inequalities for the earlier and later pairs. Those hold in an open neighborhood by finitely many earlier inequalities and one inequality at \(k+1\), propagated by scale separation. Consequently the value is locally given by a smooth two-candidate formula even at a change of index.

A center \(j\) with positive derivative weight satisfies \(\Delta _{j}Y\ge E_{j}/2\) and \(\Delta _{i}Y\le 9E_{i}/4\) for every \(i<j\). Since the largest remaining input lies between \(Y/d\) and \(Y\), these inequalities force selection within the prescribed bands up to an error \(O(1/L)\) in the rescaled logarithm. More precisely, the rescaled logarithm is above the preceding switch minus \(O(1/L)\) if a preceding switch exists, and below the next switch plus \(O(1/L)\). Choose \(L\) with slack inside each fixed band. At a mixture \(Y\) is comparable to the deciding scale \(E_{k}\). The two valid continuations have slopes at every later index within a bounded distance of that index'\(su_{i}\). Thus derivative differences are bounded. The extra Hessian term at the mixture is a bounded multiple of the outer product of those differences divided by \(E_{k}\). It affects only indices \(\ge j\). Summing through the finite depth gives the second bound in \eqref{eq:6} for \(L\) times the root price. At each point the gradient is \(L\) times a convex combination of valid leaves. A strict comparison needs a strict leaf, so take \(L\gamma >B_{0}\). Coordinate differences force equal prices whenever the \(\log \) ratio has magnitude less than the chosen margin, which we may enlarge to at least one.

Here is a direct way to handle multiple ties. At a fixed sorted base point partition the indices by equality. Let A replace each group by its arithmetic mean. For every sufficiently close \(y\), both the sorted vector \(z\) and \(Ay\) are ordered and near the base point. Sorting \(y\) only permutes within the original groups. Both gradients at \(z\) and \(Ay\) are constant on each such group, so both annihilate \(z-Ay\). Applying the two supporting inequalities proves equality of values. Thus the symmetric extension near the base point agrees with the original smooth function evaluated at \(Ay\). Its gradient agrees with the original one on the entire ordered cone by the supporting inequality there, since the gradient is preserved by averaging. Uniqueness of derivatives on that convex cone with nonempty interior gives equality of Hessians too.

Rearrangement minimizes the pairing of the ordered prices with the descending rearrangement of any other input. This extends the supporting inequalities, hence concavity, to the full open box.

To normalize the selector we avoid computing the limit of the tree at zero. Subtract the ideal entropy \(\sum x_{i}(1-\log x_{i})\). The remainder has uniformly bounded coordinate derivatives and is Lipschitz in the supremum norm, with constant at most \(dL\). Extend this real-valued Lipschitz function to the full space and subtract its value at zero. Adding back the ideal entropy with \(0\log 0=0\) gives a continuous normalized \(G\), unchanged up to a constant on the open box, with
\[
G(x)=\sum x_{i}(1-\log x_{i})+O(\sum x_{i}).
\]

Take a small box where all slopes are positive. Smoothly flatten the value by a nondecreasing concave scalar function equal to the identity on a smaller box and constant before any coordinate exits the first box. Extend constantly outside. This is possible by the positive minimum of the value on the exit sides. Use \eqref{eq:6} for deterministic small inputs. For random inputs above a given small vector \(y\) we use \(0\le g_{i}\le Cl(y_{i}),|G_{ii}|\le C/x_{i}\) and \(|\nabla _{\sqrt{x}}g_{i}|\le C/\sqrt{x_{i}}\), where \(l(v)=1+|\log v|\). These persist on the flattening transition by the bounded root gradient of \(G\) and boundedness of \(\sqrt{v}l(v)\).
\end{proof}

In the application below the comparisons include all pairs of terminal yields of each uncontrolled donor, and differences of all complete expansions of uncontrolled high vertices within each linkage, including two expansions of the same vertex. Use the finite lists from \S 2. The required fixed margin is specified in \S 9.

\section{The cost on independent samples}

In the example we integrate over \(\Omega ^{3}\). With the same rate in each direction the stationary weights of \(\mathsf{X}_{1}\) and \(\mathsf{X}_{2}\) are both \(1/2\). At the first point we therefore read \(2\mathsf{X}_{1}\) or \(2\mathsf{X}_{2}\) with equal probability, at the second \(\mathsf{Y}\), and at the third \(\mathsf{C}\). The mean of the first draw at that point is \(\mathsf{X}_{1}+\mathsf{X}_{2}\). Each point also supplies its own value of \(\mathsf{B}\). Its two unit-rate exits give \(A=-2\) and the column \(\Lambda =(3/2,1/2,0)^{T}\), the average of the two count vectors. Thus only the first two slots receive credit for \(\mathsf{B}\).

Use one independent full spatial sample per terminal group. This means a Cartesian product of copies of normalized \(\Omega \) at a common time. At position \(g\) choose one of its members \(i\) with the local probabilities \(\pi _{i}\) and put \(y_{g}=u_{i}/\pi _{i}\). The slot also supplies the local \(r\) and all donors. Let \(t=\sum y_{g},\ell =\log (1/t)\). We work with small positive \(t\). All formulas on positive inputs below precede the limit justification in \S 10.

\begin{definition}[The credited group values]

At each slot choose constant positive lengths \(L\) with \(A'L\le -1\) componentwise. Here and below a vector 1 has all entries one. Such choices hold on open patches by taking \(2N1\) at each center and using continuity. Use a finite smooth partition of unity on the resident box as probabilities of the patch choices. For a group row \(\lambda =\Lambda _{g}\) restrict to donors with \(\lambda _{i}>0\). Omitted columns cannot feed this set since reachability composes, so the length inequality persists. Across slots use a common scale \(a\) with smooth density \(\rho (a/t)/t\) supported inside \((t,2t)\), with \(\rho \) a probability density on \((1,2)\). At a fixed draw set
\[
\begin{gathered}
c_{i}=\min (b_{i},B_{c}L_{i}a^{2}),\qquad h_{i}=\min (c_{i},K_{c}L_{i}ay_{g}),\\[2pt]
j_{i}=(c_{i}-h_{i})/(PaL_{i}),\qquad \mu _{i}=Pa\lambda _{i}L_{i},\\[2pt]
z_{g}=y_{g}+\sum \lambda _{i}h_{i},\qquad Y_{g}=z_{g}+\sum n_{i}j_{i},
\end{gathered}
\]
where \(n_{i}\) are independent Poisson counts of means \(\mu _{i}\), indexed separately in each slot. The first cap \(c_{i}\) limits how much of donor \(i\) can be counted. Of that amount \(h_{i}\) is added deterministically in proportion to the selected member when the lower cap binds. The remainder enters in jumps of size \(j_{i}\). Their mean contribution is exact,
\[
\mu _{i}j_{i}=\lambda _{i}(c_{i}-h_{i}),\qquad E_{n}Y_{g}=y_{g}+\sum _{i}\lambda _{i}c_{i}.
\]

Thus the jump construction changes the distribution of the credited amount while preserving its mean. We take \(B_{c}>K_{c}\). The constants are fixed before the final tube restriction. Take the expectation \(E\) over patches, scale and counts at fixed physical samples and members. Define
\[
\begin{gathered}
H^{0}=EG(Y),\qquad Z=\sum _{\text{controlled groups}}EY_{g},\\[2pt]
H=H^{0}+4\ell Z,\qquad V=-2\asinh \sqrt{H/\delta },\qquad W=1/\sqrt{H(\delta +H)}.
\end{gathered}
\]
\end{definition}

At zero total take \(H=V=0\). Here is a uniform estimate for the expectation, including arbitrarily small selected values. For any \(0<\tau \le 1\) use monotonicity to raise each component of \(Y\) by \(\tau \). Put \(w=Y-y+\tau 1\). Along the segment \(y+rw,0<r\le 1\), every coordinate is at least \(r\tau \). Each partial derivative is at most \(L+2-\log (r\tau )\), by the logarithmic bound below one and the square-root-weighted bound above one. Compare \(G(y+rw)\) to \((r(L+3-\log \tau )-r\log r)\sum w_{i}\) by the mean value theorem, using continuity at zero. This gives
\[
0\le EG(Y)-G(y)\le (L+3-\log \tau )(\sum E(Y_{i}-y_{i})+d\tau ).
\]

At fixed scale and patch, \(E_{n}Y_{g}=y_{g}+\sum \lambda _{i}c_{i}\) by cancellation of the active part of the jump. Take \(\tau =t^{2}\). With total weighted cap at most \(Kt^{2}\) the excess is \(O(t^{2}\ell )\) uniformly, even before averaging over scale and patches. For \(2(1+d+dL)\le \ell \) and \((L+5)(K+d)t\le 1\), the normalized entropy error gives \(t\ell /2\le G(y)\le 2t\ell \). The excess is at most \(t\ell \), and the controlled mass is at most \(2t\). Hence \(t\ell /2\le H\le 11t\ell \) and \(|V|\le C(1+|\log \delta |)\). Write \(C_{0}=-dW/dH\). Then
\[
-dV/dH=W\le 1/H,\qquad W/(2H)\le C_{0}\le W/H,\qquad D^{2}V=C_{0}dH\otimes dH-WD^{2}H.
\]

Averaging the numerator before applying the outer function gives a common \(W\). The term \(4\ell Z\) provides extra price for a unary output ending in a controlled group. The lower bound on \(C_{0}\) matters even for \(H\) much smaller than \(\delta \).

\begin{definition}[The local correction]

The second part of the cost is at a \textbf{single} physical sample. Let \(\psi \) vanish for \(v\le 0\), equal \(v^{3}-v^{4}/2\) on \([0,1]\), and equal \(v-1/2\) above. One may instead integrate a smooth transition from zero to one on the unit interval, extended constantly on either side, from 0 to \(v\). It has derivative in \([0,1]\), bounded second derivative and values between \(\max (0,v-1)\) and \(\max (0,v)\). All three vanish for \(v\le 0\). For large fixed \(K\) define
\[
\begin{gathered}
f_{j}(v)=\psi (\sum _{g}\Lambda _{gj}\log (1/(X_{g}+v))-\log (1/v)-K\log (1/\sigma )),\\[2pt]
P_{i}(v)=\sum _{j}N_{ji}f_{j}(v),\qquad U=\sum _{i}b_{i}P_{i}(b_{i}),\\[2pt]
L_{*}=\sum _{i}b_{i}f_{i}(b_{i}).
\end{gathered}
\]

Here \(V\) is the outer scalar, and any terminal price pairing from \S 2 will henceforth be written explicitly as \(p\cdot \Lambda _{i}\). Define the incoming forcing
\[
I_*=\sum_{\text{high arrows }e}m_e\sum_{\text{donors }i\text{ in product}}\ \sum_{j\text{ reachable from }i}f_j(m_e),
\]
where \(m_{e}\) is the physical missing source monomial at that sample. Include multiplicity and reachability to self. \(U\) extends continuously by zero for summands with \(b_{i}=0\) or \(\sigma =0\).
\end{definition}

\begin{definition}[The full cost]

Take \(\chi \) to be a square of a smooth compact physical cutoff, supported in the small box with residents bounded above and away from zero, equal to one in the smaller box containing all sufficiently late means with \(s\) sufficiently small. Use the same cutoff at every position. Our cost \(C_{\delta }\) is the product-space integral of the member average of \(V\) times the product of these cutoffs, plus \(\langle \chi U\rangle \). The cutoff for this section is unrelated to the earlier large mass cutoff.
\end{definition}

\section{Derivatives of the main scalar}

Two derivatives in the selected value play different roles. Holding \(t\) fixed gives concavity of the numerator in that slot. Letting \(t\) change with the selected value gives the positive curvature of the outer cost in \eqref{eq:8}. Section 6 uses that curvature to compare different members of a group.

\begin{lemma}[Derivative bounds]
For fixed cap parameters and sufficiently small positive inputs, the numerator \(H\) satisfies the estimates below and the scale bound \eqref{eq:7}. Along the selected member coordinate, with all other selections fixed and \(dt=dy\), the outer cost satisfies \eqref{eq:8} in the weak sense.
\end{lemma}
\begin{proof}

In this section \(t\) is temporarily an independent external variable. Subscripts \(y,b,r\) refer to one slot, \(y\) its selected value. A prime in \(y\) includes the actual change \(dt=dy\). Write \(Z\) as the controlled inputs plus their averaged upper credits \(\sum \lambda _{i}c_{i}\). On small positive inputs the bounds are
\[
\begin{gathered}
H'\asymp l(y),\qquad -C/y\le H_{yy}\le 0,\\[2pt]
|H_{ty}|\le C(l(y)+1/t),\qquad |H_{tt}|\le C(\ell +1/t),\\[2pt]
|H_{b}|+|H_{br}|\le Cl(b),\qquad |H_{tb}|\le Cl(b)/t,\\[2pt]
|H_{r}|+|H_{rr}|\le Ct^{2}\ell ,\qquad |H_{tr}|\le Ct\ell ,\qquad |H_{yr}|\le Ctl(y).
\end{gathered}
\]

Here \(b\) derivatives vanish for \(b>Ct^{2}\). Constants can depend on all fixed amplitudes. Second derivative estimates are weak interior bounds. We give their derivation because the scale is allowed to vary in the weak test.

At fixed \(a\) and patch, \(E_{n}[n_{i}f(n)]=\mu _{i}E_{n}f(n+e_{i})\). Thus the \(b_{i}\) derivative of \(E_{n}G\) is \(\lambda _{i}E_{n}g_{g}(Y+j_{i}e_{g})\) below the upper switch and zero above. At the lower cap, when \(c_{i}>K_{c}L_{i}ay\), the deterministic shift has derivative \(\lambda _{i}K_{c}L_{i}a=(K_{c}/P)\mu _{i}\) and the jump size has derivative \(-K_{c}/P\). The count identity therefore gives the \(y\) derivative
\[
E_{n}g_{g}(Y)+(K_{c}/P)\sum _{i}\mu _{i}E_{n}[g_{g}(Y)-g_{g}(Y+j_{i}e_{g})].
\]

The second term is nonnegative, and uses the actual capped jump even above the upper switch. First derivatives match at the lower switch.

Here is a direct proof that also handles simultaneous ties. Use the supporting plane at the old count input for a finite increment and then shift the count multiplier. With \(g\) and \(h\) the mean partial and its shifted version, each donor contributes at most \(\lambda \Delta (\text{short cap})(g-h)+\lambda \Delta (\text{full cap})h\). We have \(g\ge h\ge 0\). If the jump is zero then \(g=h\). Otherwise the \(\text{short cap}\) starts on the linear \(y\) branch and its increment is bounded above by the increment of that branch. Use the supporting slope of the \(\text{full cap}\) for the second term. The resulting supporting slope in \(y\) is the displayed expression. It is continuous by dominated convergence since nearby selected values are bounded below by half their starting values. Reversing the two inputs squeezes the difference quotient. The same argument applies to \(b\) off its upper tie.

At the upper switch the donor derivative has a downward jump independent in location of \(r\) and \(y\) at fixed \(a\). At fixed \(a\), lengths and residents, the remaining dependence on \(y\) and \(b\) inside each region is through an affine argument for each count.

For a direct estimate across all switches use the shifted formula for the \(y\) derivative. An increase \(h\) in \(y\) changes only the corresponding coordinate of the sampled vector, by at most \(h\) times \(1+\sum (\lambda _{i}K_{c}L_{i}a+n_{i}K_{c}/P)\). To include any one extra count increase every \(n_{i}\) by one in this bound. Both endpoint inputs in this coordinate are at least \(y\). The curvature bound for \(G\) gives a partial price change at most \(C_{G}/y\) times that displacement. The expected envelope needs only the first moments. The supporting inequalities already give monotonicity. Thus the drop in slope lies between zero and \(Ch/y\), which proves the asserted weak \(H_{yy}\) estimate at fixed scale.

At zero counts \(z_{j}-y_{j}\le Cty_{j}\) for every \(j\). By \eqref{eq:6} the \(y\) slope of \(H^{0}\) at fixed \(a\) differs from \(g_{g}(y_{\mathrm{vector}})\) by \(\le Ctl(y)\) since all positive count moments on the event of a nonzero count are \(O(t)\), including its probability. The shifted \(b\) argument is \(\ge cb\) when its derivative is nonzero, since \(b=h_{i}+PaL_{i}j_{i}\le (K_{c}+P)L_{i}a(y+j_{i})\) there.

The first two \(t\) derivatives of the scale density integrate to zero and have \(L^{1}\) norms \(O(1/t),O(1/t^{2})\). Apply these facts to the preceding differences and to \(E_{n}G-G(y_{\mathrm{vector}})=O(t^{2}\ell )\). The bonus contributes \(4\ell Z_{t}-4Z/t\), with \(0\le Z_{t}\le Ct\), and \(Z_{tt}=O(1)\). Its mixed \(y\) derivative contributes \(O(1/t)\). For the sign of \(H^{0}_{t}\) differentiate at fixed \(a/t\). At an active lower cap the contribution to the \(a\) derivative is, with \(j=j_{i}\) and \(g=g_{g}\),
\[
\begin{gathered}
P\lambda _{i}L_{i}E_{n}[G(Y+je_{g})-G(Y)-jg(Y+je_{g})]\\[2pt]
+K_{c}\lambda _{i}L_{i}yE_{n}[g(Y)-g(Y+je_{g})]+\lambda _{i}c'_{i}E_{n}g(Y+je_{g}).
\end{gathered}
\]

Here \(c'_{i}\) denotes the \(a\) derivative. For an active index the three differentiated quantities are \(h'_{i}=K_{c}L_{i}y,\mu '_{i}=P\lambda _{i}L_{i}\) and \(\mu _{i}j'_{i}=\lambda _{i}(c'_{i}-c_{i}/a)\). Substitution into the count shift and the identity \(c_{i}/a=PL_{i}j_{i}+K_{c}L_{i}y\) give the displayed expression. All terms are nonnegative. The first bracket is \(\le Cj\) by integrating the own curvature with weight equal to distance from the lower endpoint. The second term is \(\le Cy\log (1+j/y)\le Cj\). At upper activity the shifted argument is \(\ge ca\) by \(B_{c}>K_{c}\). Inactive contributions vanish. Consequently \(H_{t}\ge -4Z/t\) and
\begin{equation}\label{eq:7}
0\le H^{0}_{t}\le C\sum _{\mathrm{active}}b_{i}/t+Ct\ell \sum _{\mathrm{upper}}1,
\end{equation}
using the union of potentially active indices over the entire band \([t,2t]\) for each patch, including ties. For precision choose the smooth scale law supported in \([5/4,7/4]\). Differentiate the count masses using preceding mass minus present mass times the rate derivative, valid also at zero rate. The first two remainders together are bounded by \(Cj\) by integrating the derivative of \(G(Y+se_{g})-(Y_{g}+s)g(Y+se_{g})\) from 0 to \(j\), since \(y\le Y_{g}\). At each patch there are only finitely many switching scales in the band. Continuity follows by domination with a constant times the upper endpoint law. The mean value inequality between switches gives a common Lipschitz bound on the band, so atomlessness and dominated convergence suffice for the external derivative. The term \(4\ell Z_{t}\) is likewise supported on upper activity. This also proves \(H'\asymp l(y)\) by the zero-count lower bound.

For resident derivatives, differentiating \(\lambda _{i}\) at fixed lengths gives
\[
h_{i}E_{n}g_{g}(Y)+PaL_{i}E_{n}[G(Y+j_{i}e_{g})-G(Y)].
\]

It is bounded by \(Cc_{i}l(c_{i})\) from the integrated \(\log \) slope. Second derivatives have two \(h\) factors times curvature \(O(1/y),\) a factor \(O(t)h_{i}\) multiplying slope differences \(O(l(y))\), or \(O(t^{2})\) times bounded second differences of \(G\). Use \(h_{i}\le Cty\).

Equivalently, for a resident path at this slot the deterministic displacement has speed at most \(Cty\). Multiplying the slot derivative of the displayed coefficient by \(y\) costs at most \(C_{G}(h_{i}+PaL_{i}j_{i})=C_{G}c_{i}\) by the one-step bound. For its size the same bound first leaves \(c_{i}\) times the shifted slope. Since \(c_{i}\le Ca(Y_{g}+j_{i})\), another comparison step of size \(a\) gives a bound \(Ca^{2}(1+|\log a|)\) uniformly down to zero donor amount. The derivative of the count law costs at most twice the uniform bound on the observable times the sum of absolute rate derivatives. Differentiating the shifted \(b\) formula uses a factor \(h_{i}\) times curvature and \(O(t)\) times differences at arguments \(\ge cb\). The \(y\) formula gives \(O(tl(y))\) in the same way.

Patch probability derivatives annihilate the corresponding patch-independent reference \(G(y_{\mathrm{vector}})\) and its \(y\) derivative. The bonus credit is linear in \(\lambda _{i}\) at fixed patch. These facts give all remaining bounds.

The differentiations are valid on positive compact sets by factorial summability. Averaging the upper kink over \(a\) with \(b=B_{c}L_{i}a^{2}\) gives locally bounded weak second derivatives. At fixed a its measure contributes favorably to \(-\operatorname{Hess} H\) in the \(b\) diagonal. Intersecting switches of different donors do not add a mixed singular measure since their locations are separate coordinate thresholds.

It follows, by shrinking the tube, that at fixed other members and physical parameters,
\begin{equation}\label{eq:8}
c(W/H)l(y)^{2}\le V''\le C[1/(ty)+l(y)^{2}/H^{2}],\qquad y^{2}V''\le C.
\end{equation}

Indeed the terms \(2H_{ty}+H_{tt}\) have size \(O(l(y)+1/t)\), absorbable since \(H(l(y)+1/t)/l(y)^{2}\le C(t+1/\ell )\). No primary sample assumption is used.
\end{proof}

\section{Exchanges and transfer to terminal members}

Internal transfers pay for variation among members of a group. We quantify this first, because a donor may deliver to a specific member whose value differs from the one selected in the test.

\begin{lemma}[Exchange]
At fixed other slots, the member average of the designated transfer contribution equals \(-Q\) for the nonnegative \(Q\) defined below. On every subinterval of the range of the member values, the two bounds \eqref{eq:9} hold with a constant uniform on the resident box.
\end{lemma}
\begin{proof}

Fix the other positions and the physical data at a group. Let \(k_{ij}\) be the designated transfer rates. For its different member choices write \(y_{i}=u_{i}/\pi _{i}\). By stationarity the exchange contribution to the member-averaged cost derivative is \(-Q\), with
\[
Q=\sum _{ij}\pi _{i}k_{ij}[V(y_{i})-V(y_{j})-V'(y_{j})(y_{i}-y_{j})]\ge 0.
\]

This follows by distributing the flux \(\pi _{i}k_{ij}y_{i}\) between the two derivatives and cancelling terms using equality of total incoming and outgoing stationary fluxes. It also holds for \(y_{i}=u_{i}/\pi _{i}+\tau _{0}\) with a common inward shift, since the subtracted constants cancel.

For a descending edge \(a>b,Q\) controls \(\int _{b}^{a}(a-v)V''(v)dv\). The descending portions of a fixed path from the largest to the smallest member cover their range. With \(M(v)=\sqrt{W/H}l(v)\), decreasing by \S 5, the square of its integral on such an edge is at most \(2\int _{b}^{a}(a-v)M(v)^{2}dv\) by integrating over the ordered triangle. Consequently on any member subinterval \([y,u]\),
\begin{equation}\label{eq:9}
\int _{y}^{u}M\le C\sqrt{Q},\qquad |W(u)-W(y)|\le C\sqrt{W(y)/H(y)}\sqrt{Q}.
\end{equation}

For the second use \(|W'|\le C\sqrt{W/H}M\). Likewise if \(V''\le N_{0}\) on the subinterval, \(\int V''\le C\sqrt{N_{0}Q}\) there, by the same triangle argument. The oscillation of \(V(y)-(y-\tau _{0})V'(y)\) is \(\le C\sqrt{Q}\): its derivative has magnitude at most \(yV''\) and \(y^{2}V''\le C\), so the square of the integral is bounded by \(2C\int _{b}^{a}(a-v)V''(v)dv\). Thus the terms differentiating \(\pi \) in the probability and in \(y\) cost at most \(\eta Q+C_{\eta }D\) for any fixed small \(\eta >0\), by subtracting a common coefficient and using \(|R_{r}|\le C\sqrt{D}\). The single-member case has zero variation.
\end{proof}

\subsection*{Two distinct payments}

The two sides of \eqref{eq:10} have different uses. The integral on the left must be compared with delivery to the actual member in \eqref{eq:11}. The reserve on the right remains available for slope and price corrections.

\begin{proposition}[Donor transfer]
For every capable row at fixed scale and patch, the donor drift and the terminal output integral satisfy \eqref{eq:10}. After averaging over scales and patches the integral per unit output coefficient obeys \eqref{eq:11} for every selected member value \(y\) and every actual receiving member value \(h\).
\end{proposition}
\begin{proof}

At fixed choices, scale and patches, take a capable row \(\lambda \). Write \(w_{0}(v)\) for \(W\) times the expected numerator slope \(g_{g}\) with extra jump \((v-K_{c}ay)_{+}/(Pa)\) in that argument, including the additive \(4\ell \) on controlled groups. Put \(w_{0}(v)=0\) above \(B_{c}a^{2}\). It is nonnegative nonincreasing and constant up to \(\vartheta =K_{c}ay\). Define
\[
\begin{gathered}
r_{i}=b_{i}/L_{i},\qquad p_{i}=w_{0}(r_{i}),\qquad f(x)=\int _{0}^{x}w_{0}(v)dv,\\[2pt]
R_{i}^{*}=f(r_{i})-r_{i}p_{i},\qquad h=-A'L\ge 1.
\end{gathered}
\]

These are local symbols for this calculation. The donor price is \(\lambda _{i}p_{i}\). All donors of this row use the same function \(w_{0}\), including its law of the unshifted \(Y\). Only its scalar input \(r_{i}\) changes. The supporting inequalities \(f(r_{j})\le f(r_{i})+p_{i}(r_{j}-r_{i})\), multiplied by \(\lambda _{i}A'_{ij}L_{j}\) and summed, give
\[
\begin{gathered}
0\ge \sum _{ij}\lambda _{i}A'_{ij}L_{j}[f(r_{j})-p_{i}r_{j}-R_{i}^{*}]\\[2pt]
=-\sum _{j}T_{gj}L_{j}f(r_{j})-\sum _{i}\lambda _{i}p_{i}(A'b)_{i}+\sum _{i}\lambda _{i}h_{i}R_{i}^{*}.
\end{gathered}
\]

Here \(\lambda A'=-T_{g}\) gives the first term, \(L_{j}r_{j}=b_{j}\) gives the second, and \(A'L=-h\) gives the third. Rearranging yields
\begin{equation}\label{eq:10}
\sum _{i}\lambda _{i}p_{i}(A'b)_{i}+\sum _{j}T_{gj}L_{j}f(r_{j})\ge \sum _{i}\lambda _{i}h_{i}R_{i}^{*}.
\end{equation}

The diagonal contributes equality in the supporting inequality. This proves the inequality also at a slope jump. The right side is a reserve with
\[
R_i^*\ge q\,(w_0(q)-p_i)_+\qquad\text{for all }q\ge0,
\]
by \(qw_{0}(q)\le f(q)\) and the supporting line. With \(q=\vartheta \) it pays for the extra lower-threshold slope on terminal losses \(\le Csy\) at primary samples. Indeed the additional slope is at most \((K_{c}/P)\sum \mu _{i}(w_{0}(0)-p_{i})\), so the required fraction is \(O(s)\) with bounded lengths and the bounded member probability divisors. With \(q=Q_{1}m\) it restores the price of an incoming donor production of size \(\le Cm\) to \(w_{0}(\min (r_{i},Q_{1}m))\), costing a fraction \(\le C/Q_{1}\). Divide the reserve among the finite requirements and choose \(Q_{1}\) large. No part of the output integral on the left is used in these estimates. If an entire inactive source column \(i\) is omitted, its reserve is zero, and its contribution on the left is \(b_{i}\sum _{j}\lambda _{j}A'_{ji}(p_{j}-w_{0}(0))\le 0\). Its omission therefore preserves \eqref{eq:10}.

Here is an explicit simultaneous allocation. At each row and draw put \(R_{i}=\lambda _{i}h_{i}R_{i}^{*}\) with \(h\) from \eqref{eq:10}. Give half of \(R_{i}\) to the terminal slope correction. Its charge is at most \(CsR_{i}\), since \(y(K_{c}/P)\mu _{i}=\vartheta \lambda _{i}L_{i}\), with \(\vartheta =K_{c}ay\) and \(\mu _{i}=Pa\lambda _{i}L_{i}\). The constant includes the physical rate bound and the largest length. Count all possible incoming high occurrences at \(i\) with multiplicity, and bound their number by a single integer \(N_{\mathrm{in}}\ge 1\). Give each \(R_{i}/(2N_{\mathrm{in}})\). A rate \(\le C_{\mathrm{in}}m\) charges at most \(C_{\mathrm{in}}R_{i}/Q_{1}\) since \(h_{i}\ge 1\). Thus \(Q_{1}\ge 2N_{\mathrm{in}}C_{\mathrm{in}}\) and then \(Cs\le 1/2\) suffice. This allocation works before averaging. Where a direct terminal loss has already been replaced by a group loss, use the bound on that loss in \S 9.2. The lower threshold lies strictly below the upper switch because \(\vartheta \le K_{c}a^{2}<B_{c}a^{2}\) by \(y\le t\le a\).

\par\smallskip\noindent\emph{Paying the output integral.}

Fix the actual receiving member value \(h\) and any selected value \(y\) of the group. Write \(t=t_{0}+y\) with the other inputs fixed. For donor \(i\) define \(D_{0}(p,y)\) as the average in \(a\) and patches of \(w_{0}(p/L_{i})\). Let \(d_{i}^{*}=\min (b_{i},C_{B}t^{2})\), where \(C_{B}\ge 4B_{c}\max L_{i}\). After the change of variable \(p=L_{i}v\) the averaged demand per unit output coefficient on the left of \eqref{eq:10} is \(\int _{0}^{d_{i}^{*}}D_{0}(p,y)dp\). With \(S=-V'\) we claim
\begin{equation}\label{eq:11}
\int_0^{d_i^*} D_0(p,y)\,dp\le b_{i}S(h)+C[d_{i}^{*}+d_{i}^{*}WZ/t+\sqrt{d_{i}^{*}Q}].
\end{equation}

\textbf{Case 1.} When \(h\le y\), use \(D_{0}\le WH_{y}\le S(y)+4WZ/t\) and monotonicity of \(S\).

\textbf{Case 2.} When \(h>y\), we need a point \(u\) close enough to \(y\) for the added jump to cover the displacement. If \(u\) falls short of \(h\), we also need it far enough from zero to control curvature on \([u,h]\). Both requirements are met by taking \(u=\min (h,\max (y,c_{1}p/t))\) for a small constant independent of patches, with \(c_{1}C_{B}\le 1\). Then \(t_{u}=t_{0}+u\) is comparable with \(t\). At fixed a contributing to \(D_{0}\) the random argument increases by at most \(2(u-y)\) when changing \(y\) to \(u\). Jumps are nonincreasing and the deterministic derivative is \(\le 1+Ct\). Other arguments do not change at this fixed \(a\). If \(u>y\), take \(c_{1}\) sufficiently small that \(p/L_{i}\ge 2K_{c}ay\) and the added jump dominates \(2(u-y)\). Thus own concavity bounds the shifted slope by the unshifted one at \(u\) with the old external scale. Above the upper cap a zero price satisfies the same bound. Averaging and using the nonnegative lower-threshold contribution yields \(D_{0}/W(y)\le H_{y}(u,t)\).

Also \(D_{0}/W(y)\le C(1+|\log (p/t)|)\) by the lower bound on \(y\) or the added jump. Replace \(W(y)\) by \(W(u)\) \textbf{on this shifted numerator first}. By \eqref{eq:9} this costs \(\le C\sqrt{Q/p}\) since \(\sqrt{p}(1+|\log (p/t)|)\le Ct\ell \) for \(p\le C_{B}t^{2}\). This includes \(u=h<c_{1}p/t\). Now use \(H_{y}(u,t)\), change the scale to \(t_{u}\), and insert the full derivative. The error is bounded by
\[
CW(u)[(u-y)l(u)+(u-y)/t+Z(u)/t_{u}].
\]

The first term is \(O(1)\) since \(W(u)ul(u)\) is bounded. The upper caps give \(Z(u)\le Z(y)+(u-y)+Ct_{u}^{2}\), and \(W(u)\le W(y)\). Since \(W(u)H(u)\le 1\) and \(l(u)\ge 1,W(u)\le M(u)\). Thus \(W(u)(u-y)\le \int _{y}^{u}M\le C\sqrt{Q}\) by \eqref{eq:9}. Dividing by \(t\) gives an error at most \(C\sqrt{Q/p}\). Finally if \(u<h\), \eqref{eq:8} gives \(V''\le C/p\) throughout \([u,h]\), using its lower endpoint \(\ge c_{1}p/t\) and running total \(\ge t\). Hence \(S(u)-S(h)\le C\sqrt{Q/p}\). Integration proves \eqref{eq:11}.

Average \eqref{eq:11} over the selected \(y\) with its stationary law. The physical arrival is paid at the actual member \(h\): the derivative of \(u_{i}/\pi _{i}\) has its probability divisor cancelled by the probability of choosing \(i\). Equation \eqref{eq:11} applies separately to every actual output, without assuming they arrive in stationary proportions.
\end{proof}

\section{The one-point correction}

A reaction at one point can create a donor where the receiving groups are particularly scarce. An average over separate group samples need not detect that coincidence. The term \(U\) tests the donor and all receiving groups at the same point. We now prove its drift estimate \eqref{eq:12}.

\begin{proposition}[Local correction]
For \(K\) sufficiently large and \(\sigma \) sufficiently small, the correction \(U\) of Definition 4.2 satisfies \eqref{eq:12}. Its gradient and Hessian are bounded after weighting each differentiated coordinate by the square root of its concentration.
\end{proposition}
\begin{proof}

Return to the notation of \S 4. On the support of \(f_{j}(v)\) or its nonzero derivatives, \(v\le \sigma ^{4}\) by bounding all logarithms by \(\log (1/v)\) and taking \(K\) large relative to the column sums. Also
\[
b_{j}\le C(v\sigma ^{K}+D).
\]

For controlled \(j\) this follows directly. Otherwise the exact convex yield identity gives a complete monomial at \(X+v\) of size at most \(v\sigma ^{K}\), and the tree comparisons apply. For \(i\) reaching \(j,b_{i}\le C(b_{j}+D)\). Thus activity at \(v=b_{i}\) implies \(b_{i}\le CD\). If \(v=m_{e}\) is a high monomial producing \(i\) then \(v\le C(b_{i}+D)\), and activity implies \(v+b_{i}\le CD\) as well.

With \(\xi _{i}\) the production of donor \(i\) by extra terminal outputs, the full local drift satisfies
\begin{equation}\label{eq:12}
DU\cdot R\le -L_{*}+CI_{*}+CD+\sum _{i}(\kappa _{i}b_{i}+\xi _{i})P_{i}(b_{i}).
\end{equation}

Here are the details. At fixed \(X,\sigma ,r\) the functions \(f_{j}\) are uniformly Lipschitz in \(\log v\). Differentiating \(b_{i}P_{i}(b_{i})\) gives \(P_{i}(b_{i})\) plus a bounded remainder on active support. The drift of \(b_{i}\) is bounded by \(C(b_{i}+D)\) from the incoming edge estimates. Group derivatives at fixed \(\sigma \) are nonpositive and bounded by \(Cb_{i}/(X_{g}+b_{i})\) per active summand. The group loss is \(\le C\sigma X_{g}\) since designated exchanges preserve totals and other singleton terms cannot decrease them. The \(\sigma \) derivative costs \(O(b_{i}/\sigma )\) against a field \(O(\sigma )\). Resident derivatives cost \(Cb_{i}l(b_{i})\sqrt{D}\), hence \(O(D)\) by activity. These estimates leave only the \(P_{i}\) terms.

For \(P(v)=f(v)^{T}N\) we have \(P(v)A'=-f(v)^{T}\). The off-diagonal errors on using the same argument in a column are \(A_{ji}b_{i}[P_{j}(b_{j})-P_{j}(b_{i})]\). If nonzero, some reachable descendant is active at one endpoint, and \(b_{i}+b_{j}\le CD\) by the preceding estimates and \(b_{i}\le C(b_{j}+D)\). For \(b_{j}\ge b_{i}\) use \(b_{i}\log (b_{j}/b_{i})\le b_{j}/e\). Otherwise the actual singleton arrow producing \(j\) has source \(\ge cb_{i}\) and target \(\le Cb_{j}\) in normalized units, so \(b_{i}\log (b_{i}/b_{j})\le C(D+b_{i})\). This uses the directed cost. More generally for positive \(x,y\) and normalized source and target \(a,b\) with \(x\le Ca\) and \(b\le Cy\), one has \(x|\log x-\log y|\le C[(a\log (a/b)-a+b)+Cx]+y\). For \(x\ge y\) apply \(\log z\le z-1\) at \(z=bx/(ay)\) and multiply by \(a\). For \(x\le y\) apply it at \(z=y/x\). This same bound covers both replacements. For high production discard losses and replace \(P_{i}(b_{i})\) by \(P_{i}(m_{e})\). If the difference is nonzero the same argument bounds \(b_{i}+m_{e}\) by \(CD\) and controls the \(\log \) difference times \(m_{e}\), using the actual incoming arrow. The remaining terms give \eqref{eq:12}.

The root-weighted Hessian entries \(|U_{ij}|\sqrt{u_{i}u_{j}}\) are bounded. At fixed \(\sigma ,r\) the second derivatives per active \(b\) summand are bounded by \(C/b\) in \(bb,C/(X_{g}+b)\) in \(bX_{g}\) and \(Cb/[(X_{g}+b)(X_{h}+b)]\) in \(X_{g}X_{h}\). The \(\sigma \) terms give \(C/\sigma \) and \(Cb/\sigma ^{2}\). Two resident derivatives cost at most \(Cbl(b)^{2}\), and a resident derivative mixed with \(b\) or \(X_{g}\) costs \(Cl(b)\) or \(Cbl(b)/(X_{g}+b)\). Terms mixed with \(\sigma \) cost \(Cbl(b)/\sigma \). All stated bounds are sufficient after root weighting. The same calculation bounds the root-weighted gradient.
\end{proof}

\section{Joint samples, parameters and the reaction estimate}

In the example the two possible choices at the first point need not give the same derivative. Nor does exchanging the first and second points leave an individual term unchanged. The product integral, however, is unchanged by relabeling the points. We exploit that symmetry before estimating the error of any assignment.

The scales in this section are distinct. The symbol \(\sigma \) is the missing mass at one point, \(s\) its spatial mean and \(t\) the sum of selected values across slots. Their comparability below is a conclusion on the primary event.

At a fixed time let \(E\) be the sum over full samples of squared distances in roots from the mean vector, \(D_{*}\) the sum of \(D\) over samples, and \(J=E+D_{*}\). Use brackets for averaging uniformly over permutations of full samples among positions and then over the stationary member choices. This does not change spatial integrals. We shall use the primary event \(J\le c_{0}s\), with \(c_{0}\) fixed sufficiently small. It is invariant under permutation. These events and the comparison prices below are estimates only, never differentiated in a test.

On this event every full sample has \(\sigma \) comparable to \(s\). By \eqref{eq:3}, \eqref{eq:4} the sum \(t\) for every assignment is comparable to \(s\): the total donor contribution is \(O(s^{2}+D_{*})\), and the vector of selected terminal roots differs from the vector of root group totals at the means by \(O(\sqrt{J})\). All physical cutoffs equal one.

To be precise about member weighting, at fixed choices a terminal member drift is multiplied by its selection indicator divided by \(\pi _{i}\), whereas a donor or resident drift in that same slot is included for every member choice. Prices from the chain rule are summed over rows, with each evaluated at its own full sample. Replacing an actual member price by the conditional average means summing out only that group choice with all other choices fixed. An unweighted grouped drift then has that same averaged multiplier, with no selection indicator.

Write \(T_{s}=\log (1/s),W_{0}=[sT_{s}(\delta +sT_{s})]^{-1/2}\). We have \(W\asymp W_{0}\). A high monomial of maximum \(m\) across samples varies in roots by \(\le C\sqrt{sE}\), since a spare missing molecule remains. Its rate, including any smooth coefficient evaluated at residents, varies by \(\le C\sqrt{smE}\).

Any fixed substitution by terminal trees in a high vertex preserves its size in both directions up to constants and additive \(CsJ\). To see this, replace one factor at a time using the two-way edge estimates down its fixed tree; another factor stays \(O(s)\). Changing terminal leaves independently across samples or members costs the same by \eqref{eq:3} and the spare factor. This also holds at group coordinatewise maxima. Any high vertex containing a controlled factor has size \(\le CsJ\).

Choose \(K_{c}\) large enough that \(b_{i}>K_{c}aL_{i}y_{g}\) in a contributing row implies \(b_{i}\le CD\) by \eqref{eq:4}. Upper activity also implies \(D\ge cs^{2}\). Therefore \(E_{n}\sum (Y_{g}-z_{g})\le CD_{*}\) and a nonzero displacement has probability \(O(s)\). Any two deterministic arguments \(z\) differ by \(O(\sqrt{J})\) in roots: replacing \(h_{i}\) by \(b_{i}\) costs \(O(D_{*})\) additively, then use the root norm of a sum of squares with smooth positive coefficients. Also \(y\le z\le 2y\). Consequently \(H\) oscillates by \(O(\sqrt{sJ}T_{s})\). For deterministic inputs use the root gradient bounded by \(C\sqrt{s}T_{s}\). For the random increment use the concavity modulus \(CJ(1+|\log J|)\le C\sqrt{sJ}T_{s}\). For the controlled bonus use \(Z\le CJ\). Thus
\begin{equation}\label{eq:13}
\osc W\le CW_{0}\sqrt{J/s},\qquad \osc _{\mathrm{members}}W\le C\sqrt{Q_{*}W_{0}/(sT_{s})},
\end{equation}
where \(Q_{*}\) averages the summed conditional \(Q\) over permutations and choices of the other members. The latter bound follows from \eqref{eq:9}, changing one member at a time. All conditional weights have fixed positive lower bounds.

We work in units of gain, the negative of the cost derivative. Retain the exchange gain \(Q_{*}\) except for fixed small fractions \(\eta \) used in estimates. For any singleton donor input whose \(b_{i}\le CJ\), \eqref{eq:10}--\eqref{eq:11} pay the linear field with error \(\eta Q_{*}+C_{\eta }J\), retaining the reserve on the right of \eqref{eq:10}. Indeed \(d_{i}^{*}\le b_{i}\) and \(d_{i}^{*}WZ/t\le CJ\). When using \eqref{eq:10} the donor part includes its full column and terminal output. Columns needing a signed replacement will be treated in \S 9. For an incoming high production at physical monomial \(m\) the restored slope from \eqref{eq:10} may use a jump \(\le \varepsilon m/s\), for any fixed small \(\varepsilon >0\). Choose \(P\) sufficiently large after \(Q_{1}\), and \(B_{c}\) large enough that \(Q_{1}m<B_{c}a^{2}\). Contributions of the scale derivative on high terms cost \(O(J)\): the negative part is \(\le 4Z/t\), the positive part bounded by \eqref{eq:7} plus \(Ct\ell \) on upper activity. Multiply by \(W\) times the \(O(s^{2})\) total rate, using activity and \(W\le C/(sT_{s})\). The lower-threshold extras on terminal losses are handled as in \eqref{eq:10}. Gains from \(\kappa b\) and terminal extras are kept distinct.

\subsection*{Resident coefficients}

The resident dependence from \(\pi \) was treated by \eqref{eq:9}. For each donor \(i\) let \(\bar b_{i}\) be its maximum over the samples. If \(\bar b_{i}\le C_{1}J\), its \(\lambda \) derivative after multiplication by \(W\) costs at most \(C\sqrt{\bar b_{i}}\) because \(c\le \min (\bar b_{i},Ct^{2})\) gives \(\sqrt{c}l(c)\le Ct\ell \). For \(\bar b_{i}>C_{1}J\) all its values are comparable to \(\bar b_{i}\) by root oscillation. It is uncontrolled, every representative monomial is comparable to \(\bar b_{i}\) at every sample by the two-way tree estimates, and any involved member has \(y_{g}\ge c\bar b_{i}/s\). Thus \(\bar b_{i}\le Cs^{2}\) and the donor is uncapped in every contributing row by taking the amplitudes large. In differentiating patch probabilities one may subtract the expectation with all small donors deleted. The remaining large credits are independent of the patch. The discarded terms cost at most \(C\sum c_{i}l(c_{i})\) by the entropy modulus on the mean increment including the bonus. Hence the small and patch contributions multiplied by \(|R_{r}|\le C\sqrt{D}\) cost \(O(J)\).

For a large donor the derivative in \(\lambda _{gi}\) is exactly \(b_{i}Eg_{g}(Y)\) before \(W\). There is no controlled bonus in those rows. Choose one common deterministic \(z^{\circ}\) for all permutations. Replacing \(Eg_{g}(Y)\) by \(g_{g}(z^{\circ})\) costs at most \(C\sqrt{s/\bar b_{i}}\sqrt{J}\) by \eqref{eq:6} in root variables, since the own coordinate stays \(\ge c\bar b_{i}/s\) on the joining segment and the expected squared root displacement is \(O(J)\). Replace \(W\) as well by a common reference value using \eqref{eq:13}. These errors multiplied by \(\bar b_{i}\sqrt{D}_{*}\) are \(O(J)\) since \(\bar b_{i}\le Cs^{2}\) and \(\bar b_{i}\log (Cs/\bar b_{i})\le Cs^{2}T_{s}\). At \(z^{\circ}\) all yield monomials of \(i\) are comparable with \(\bar b_{i}\), with fixed constants, so \eqref{eq:6} imposes equal heights. Thus \(g(z^{\circ})\cdot \Lambda _{i}(r)\) is constant in \(r\) by the exact finite representation. Upon averaging permutations each full sample supplies every row equally often, with \(b_{i}\) and its resident velocity kept together. The paired derivative therefore vanishes exactly.

\subsection*{The two extra physical donor inputs}

If \(P_{i}(b_{i})>0\), then \(b_{i}\le \sigma ^{4}\), below the upper cap. Since the support of \(\Lambda _{j}\) is contained in that of \(\Lambda _{i}\) for \(j\) reachable from \(i\), choosing \(K\) large gives
\[
P_{i}(b_{i})\le C\sum _{g:\Lambda _{gi}>0}(\log (1/(X_{g}+b_{i}))-2T_{s})_{+}.
\]

On the zero-count event the shifted numerator argument for its donor derivative is \(\le C(X_{g}+b_{i}/s)\). By \eqref{eq:6} the corresponding slope dominates a fixed positive multiple of the indicated positive part. The probability of that event is bounded below, and other slopes are nonnegative. Average over permutations so each physical input is evaluated at its own sample in every contributing row with fixed positive frequency. Since \(W\ge cW_{0}\), the actual positive inputs \(\kappa _{i}b_{i}\) and \(\xi _{i}\) pay the last sum in \eqref{eq:12} upon shrinking \(s\). These inputs were not part of \eqref{eq:10}.

\section{The high reaction comparison}

In the example, the two high complexes adjoining \(\mathsf{B}\) have missing monomials \(\mathsf{X}_{1}\mathsf{Y}\) and \(\mathsf{X}_{1}^{2}\). Their ratio at a positive point is \(\mathsf{Y}/\mathsf{X}_{1}\). The added reaction also brings \(\mathsf{X}_{1}^{3}\) into this projected component. Near the face, \(\mathsf{X}_{1}^{3}\) is small relative to \(\mathsf{X}_{1}^{2}\), so comparing just the first two monomials would miss an important disparity.

We split the argument by the entire component. If its maximum is small, an error estimate suffices. If its maximum is large but a second high monomial is much smaller, a path between them yields a logarithmic gain. When all high monomials are comparable and large enough, we use an exact sign instead.

Work by projected linkage, always retaining each donor singleton'\(s\) entire outgoing column. Original linkages projecting into a component are retained whole when using balance. A linkage involving a controlled donor singleton reaches a high vertex containing a controlled label or a controlled terminal singleton: follow the path witnessing control up to its first nonunary arrow, or to the internal departure with an extra product. A controlled terminal singleton can follow the designated chain to the first extra departure, also reaching a controlled high vertex. A linkage without high vertices therefore contributes only exchanges or no changing missing terms, since a donor admits a finite completion and no external unary arrow can enter an ordinary terminal group.

In a linkage with high vertices write \(m_{v}\) for the maximum physical missing monomial at vertex \(v\) over slots and \(M=\max_{v\text{ high}}m_v\). Take the \textbf{exact regime} to mean
\[
M>K_1sJ\qquad\text{and}\qquad m_v\ge M/H_0\quad\text{for every high vertex }v,
\]
with \(H_{0}\) large and \(K_{1}/H_{0}\) sufficiently large. Such a linkage is uncontrolled throughout, by the preceding path property and \S 8. If any singleton or high vertex exceeds \(C_{1}J\) in a sample, then all vertex monomials at all slots are comparable with it by a fixed factor. This follows by the finitely many root comparisons along paths and between samples, absorbing the additive \(CJ\) error by choosing \(C_{1}\) large. Thus that linkage is exact after \(H_{0}\) is sufficiently large and \(s\) sufficiently small.

\subsection{The other linkages}

We first compare rates at common prices in \eqref{eq:14}. We then show how a path through the linkage pays the term proportional to \(W_{0}M\) whenever \(M\) is too large to absorb directly.

\begin{proposition}[Small or separated monomials]
On the primary event, for each linkage with high vertices outside the exact regime, the averaged gain of each high arrow satisfies \eqref{eq:14}. With the choices of \S 9.3 the summed gain is bounded below by a positive multiple of the incoming forcing weighted by \(W_{0}\), less the selective loss weighted by \(CsW_{0}\) and errors bounded by \(C_{\varepsilon ,\eta }J+\eta Q_{*}\). Here the forcing and loss are the corresponding averaged contributions for that linkage.
\end{proposition}
\begin{proof}

Here \eqref{eq:10}--\eqref{eq:11} apply to all donor columns. Use the \textbf{same} prices for every high arrow of the linkage, independent of members and assignments.
\[
\begin{gathered}
d_{g}=\max _{\mathrm{samples}}X_{g}+J+\varepsilon M/s,\\[2pt]
p_{g}=\log (1/d_{g})+4T_{s}1_{\text{g controlled}}.
\end{gathered}
\]

These are positive and bounded by \(C\log (Cs/(\varepsilon M))\). Price a terminal at \(p_{g}\) and a donor at \(p\cdot \Lambda _{i}\) at its physical residents. Let \(A_{e}\) be product price minus source price with multiplicities. For each high arrow \(e\) its remaining averaged gain is at least
\begin{equation}\label{eq:14}
[W]\,\operatorname{avg}_{\mathrm{samples}}\big(\text{actual rate}_e\,A_e\big)-CW_{0}M-C_{\varepsilon ,\eta }J-\eta Q_{*}.
\end{equation}

The coefficient of \(W_{0}M\) here can be fixed independently of \(\varepsilon \) by shrinking the tube last.

To prove \eqref{eq:14}, after restoration every produced input to the selector has expectation \(\le Cd_{g}\). Indeed, \(z_{g}\le 2y_{g}\), the random increment has mean \(\le CD_{*}\), and the extra shift is \(\le \varepsilon M/s\). Its expected \(\log \) slope is bounded below by \(\log (1/d_{g})-C\), since the positive part of the \(\log \) of the ratio to \(d_{g}\) is bounded in expectation by its mean ratio. Where flattening changes that estimate, the probability of exit is \(\le CD_{*}\) since it requires a fixed size excess; its cost against the proxy is \(\le CD_{*}\log (1/d_{g})\le C\) because \(d_{g}\ge J\). The controlled bonus differs from \(4T_{s}\) by \(O(1)\). All constants in this step can be fixed before \(\varepsilon \) by taking the deterministic perturbations small and using the uniform cap activity bound.

For a consumed terminal the evaluated argument is at least its \(y\). For a consumed donor with a nonzero price in this row it is at least \(c(y+b_{i})\): if below twice the lower threshold use \(y\), otherwise use the shift \(\ge cb_{i}/s\). This lower factor may be taken absolute after shrinking for fixed amplitudes and \(P\). Denote \(y\) or \(y+b_{i}\) by \(v\). Then \(d_{g}\le C(v+J+\varepsilon M/s)\) by \eqref{eq:3} and root discrepancies. On a physical source of size \(m\) we have \(v\ge cm/s\) by the spare factor. The adverse price error times \(m\) is at most
\[
Cm[1+\log (1+C(sJ+\varepsilon M)/m)]\le C(m+sJ+\varepsilon M).
\]

These bounds allow the bounded indicator divided by \(\pi \) on a direct member term and the smooth coefficients \(\lambda \) on donor terms. Multiplication by \(W\) costs at most \(CW_{0}M+CJ\).

To remove the member dependence of \(W\) in the proxy terms use \eqref{eq:13} and their total absolute bound \(CM\log (Cs/(\varepsilon M))\) before division. Young'\(s\) inequality costs \(\eta Q_{*}\) plus
\[
C_{\eta }W_{0}M\cdot M\log ^{2}(Cs/(\varepsilon M))/(sT_{s}).
\]

The last multiplier is uniformly small for small \(s\) at fixed \(\varepsilon \) by \(M\le Cs^{2}\). Now member averaging cancels the indicators.

Between permutations each resulting rate row oscillates by \(\le C\log (Cs/(\varepsilon M))\sqrt{sME}\) by \S 8. Multiply by the first bound in \eqref{eq:13}. This costs \(O_{\varepsilon }(J)\), since \(\sqrt{M}\log (Cs/(\varepsilon M))\le C_{\varepsilon }sT_{s}\). Averaging the separate rows now gives exactly the physical pairing at common prices averaged over samples. This proves \eqref{eq:14}.

Write \(R_{0}=M+sJ\). A baseline target height is at least \(\log (1/R_{0})-C\). Indeed take minimizing trees from \eqref{eq:5}. For a direct high target or a first high hit \(w\) the completed monomial at \(d\) is \(\le C(m_{w}+sJ+\varepsilon M)\). Use the two-way substitution at the coordinate maxima and retain a spare \(O(s)\) factor when adding \(J+\varepsilon M/s\). Bonus terms help. For a unary terminal end the group is controlled, so \(d_{g}\le C(J+\varepsilon M/s)\) and price is at least \(\log (1/(sJ+\varepsilon M))+3T_{s}-C\). For any prescribed first-hit segment to \(w\), \eqref{eq:5} therefore gives a fixed positive fraction of the additional amount
\[
\log^{+}(R_{0}/(m_{w}+sJ+\varepsilon M)),
\]
up to constants, putting \(m_{w}=0\) at a unary end. This includes direct hits.

For an active \(f_{j}(m)\) in \(I_{*}\) use the alternative prescription ending in the open donor \(j\). At the given physical slot \(d_{g}\le C(X_{g}+m)(1+R_{0}/m)/s\). The loss relative to the \(\log \) arguments of \(f_{j}\) is at most \(T_{s}+C+\log (1+R_{0}/m)\) per unit weight. Since \(K\) exceeds the column sums with slack, the open price \(p\cdot \Lambda _{j}\) alone is at least
\[
\log (1/R_{0})+f_{j}(m)-C[1+\log (1+R_{0}/m)].
\]

The error multiplied by \(m\) is \(O(R_{0})\). Average the separate valid bounds for the finitely many path and active forcing requirements. This preserves a fixed positive share of every needed gain.

For a high source with \(m_{v}\) above a sufficiently large fixed multiple of \(sJ\) all its factors are uncontrolled. Its exact expansions at group maxima have monomial \(\ge cm_{v}\) by \S 8. Increasing to \(d\) decreases the price and no controlled label occurs. Thus the source costs at most \(\log (1/m_{v})+C\). Its expense relative to the baseline after multiplication is \(O(R_{0})\) since \(m_{v}\log (R_{0}/m_{v})\le R_{0}/e\). On remaining sources \(m\le CsJ\). A consumed terminal costs at most its own \(\log \) plus \(CT_{s}\). For a consumed donor, \(X_{g}+b_{i}\le Cd_{g}\) by \eqref{eq:4} in each capable row. Its price is at most \(\log (1/b_{i})+CT_{s}+C+f_{i}(b_{i})\). Consequently the source costs at most \(\log (1/m)+CT_{s}\) plus these excesses. Use \(m\log (R_{0}/m)\le R_{0}/e,mT_{s}\le CsJT_{s}\) and \(mf_{i}(b_{i})\le Csb_{i}f_{i}(b_{i})\).

Summing \eqref{eq:14}, this gives \(cW_{0}\) times the average incoming forcing less \(CsW_{0}\) times the average \(L_{*}\), up to costs \(CW_{0}M+C_{\varepsilon ,\eta }J+\eta Q_{*}\) and the additional path gains. For \(M\le K_{1}sJ\) the \(M\) cost is affordable.

Otherwise outside the exact regime take a simple path from a maximizing high vertex to one of size \(<M/H_{0}\). Stop also at a terminal singleton if encountered. Split at high vertices. Each segment starts with a high arrow and proceeds only through singleton vertices to the end of that segment. The average physical source rate is \(\ge cm_{v}\). Thus each path payment divided by \(W_{0}M\) dominates a fixed fraction of
\[
q_{v}\log^{+}(1/(q_{w}+1/K_{1}+\varepsilon )),\qquad q_{v}=m_{v}/M,
\]
putting zero at a terminal end. The number of segments is bounded by a fixed \(N\). For any required large \(A\ge 1\) put \(l_{0}=1\) and \(l_{j+1}=\exp (-A/l_{j})/2\). Take \(1/K_{1}+\varepsilon <l_{N}\) and \(1/H_{0}<l_{N}\). If all displayed quantities were \(\le A\), induction along the path would give \(q\ge l_{j}\) at step \(j,\) a contradiction. Choose \(A\) to pay the full \(M\) allowance. This argument does not require any lower bound on the nonmaximal monomials.
\end{proof}

\subsection{Exact linkages}

We first evaluate all rates at a common reference point. The selector makes the price independent of how a donor is expanded. Stationarity then gives the sign, and permutation averaging transfers it to the sampled points.

\begin{proposition}[Comparable monomials]
For an exact linkage on the primary event, the incoming forcing vanishes. The reference pairing is nonnegative. After averaging the assignments, the gain is bounded below by \(-C_{H,\eta }J-\eta Q_{*}\) for each prescribed positive exchange share \(\eta \), with the choices of \S 9.3.
\end{proposition}
\begin{proof}

Every complete expansion of a high vertex at \(z\) has monomial comparable to the physical one at every slot, with constants fixed before \(H_{0}\) by the two-way estimates, absorbing \(CsJ\) into the individual \(m_{v}\) by taking \(K_{1}/H_{0}\) sufficiently large and using \(y\le z\le 2y\). Every represented group has all its member inputs \(\ge cM/(H_{0}s)\) by the spare factor. This holds also for each group reachable from a singleton, by following a unary path to a first high vertex and completing.

It suffices to choose \textbf{one fixed finite completion per reachable species}, including the trivial terminal completions. Denote its count vector by \(Y_{i}\). For a departure with missing product multiplicities \(a\), compare \(Y_{i}\) with \(\sum _{j}a_{j}Y_{j}\). Both are completions of \(i\). We need this ratio only for species in the forward closure of the factors of high vertices.

For a fixed completion, induction gives two-way comparisons with additive error \(CJ\) at \(X\) or \(z\). At a product take the product of the individual multiplicative bounds if every input on the side being bounded exceeds twice its error threshold. Otherwise keep the small input and bound all others by one. For high products retain one additional \(O(s)\) input in this last case. This gives \(CsJ\) for the high comparison.

For a species \(i\) in this closure choose a path to it from a factor of a high vertex \(v\). Keeping one spare factor at \(v\) gives \(m_{v}\le Cs(u_{i}+J)\) by the fixed path estimates. Therefore \(m_{v}\ge M/H_{0}\) and \(M>K_{1}sJ\) force \(u_{i}\ge BJ\) for any previously fixed \(B\) once \(K_{1}/H_{0}\) is large enough. Fix the thresholds for the two indicated completions of \(i\) before choosing \(H_{0}\). For example, if \(u\le C(y+J),y\le C(u+J),C\ge 1\) and \(u\ge 2CJ\), then \(u/(2C)\le y\le 2Cu\). Consequently the two \(\log \) monomials differ by at most \(2\log (2C)\), independently of \(H_{0}\). Donors preceding a first high hit need a separate upper bound below.

We next show that the incoming forcing vanishes. For a missing species \(i\) and a reachable donor \(j\), including \(j=i\), put \(V_{j}(v)=-\sum _{g}\Lambda _{gj}\log (X_{g}+v)\). The activity estimate behind \eqref{eq:12} gives a constant \(C_{\mathrm{act}}\ge 0\) independent of the threshold \(t\) and probe \(v>0\) such that
\[
\log v+V_{j}(v)>t\qquad \Rightarrow \qquad u_{i}\le C_{\mathrm{act}}(\exp (-t)v+D).
\]

Put \(C=2C_{\mathrm{act}}+1\). If \(u_{i}>CD\), choose \(t=\log v-\log u_{i}+\log C\). The conclusion would imply \(u_{i}\le C_{\mathrm{act}}(u_{i}/C+D)\le 2C_{\mathrm{act}}u_{i}/C<u_{i}\). Hence \(V_{j}(v)\le \log C-\log u_{i}\) for every positive \(v\). Continuity gives the same at zero because all \(X_{g}\) are positive. The estimate requires \(X\) to dominate the terminal members. Common constants suffice over the finite choices of \(i,j\).

For each exact high vertex its physical monomial at every sample is \(\ge cM/H_{0}\) and every factor \(i\) satisfies \(u_{i}\gg J\) by the spare factor. Apply this estimate at \(v=0\) with \(j=i\) to donor factors. Terminal prices obey the same bound since \(X_{g}\ge u_{i}\). Adding with multiplicity bounds the high product price by \(\log (1/M)+O_{H}(1)\). For a downstream donor \(j\) reached from a factor \(i\) the same estimate gives \(V_{j}(0)\le \log C-\log u_{i}\le \log (1/M)+O_{H}(1)\) since all the other factors are at most one. In \S 9.1 the argument applies to a large source using groupwise maxima in place of \(X\) and \(v=J+\varepsilon M/s\). Its monomial is comparable to its maximum at every sample by the root variation bound, and its reachable groups have no controlled bonus.

For a singleton donor in the linkage outside that set, every departure reaches either another singleton in the linkage or a high vertex. An exact linkage has no terminal singleton. The high product price is at most \(\log (1/M)+O_{H}(1)\) by the fixed completions and the preceding bound on all its factors. The same uniform upper bound holds on the remaining singletons by the zero-change equation and paths to high hits. More explicitly, a larger maximum would propagate unchanged along every positive unary departure until reaching a high product, a contradiction. Every donor reached from a high product is covered, since such paths either stay within singleton vertices or enter a high product and then its expanded descendants. For \(m\le M\), replacing \(X\) by \(X+m\) only reduces \(V_{i}\). Therefore the score is at most \(O_{H}(1)-K\log (1/\sigma )\), which is negative after shrinking the tube. This proves the vanishing of the incoming forcing.

For every positive donor production restore the full unshifted price by \eqref{eq:10}, choosing \(K_{c}\) so \(K_{c}ay_{g}\ge Q_{1}M\). A negative donor term can also be bounded below using the unshifted price, by monotonicity. We explain the order of the member replacement.

If \(M\) or any singleton exceeds \(C_{1}J\), use the full signed terminal drift of this linkage at each member before splitting its singleton and high terms. Every vertex is comparable with \(M\) and all singleton columns and their donor children are uncapped, increasing \(C_{1}\) in the classification to exceed the fixed inactivity threshold after the path comparisons. The full physical member drift of this linkage is \(O(\sqrt{MD_{*}})\) by original balance. The full member price \(S\) has derivative bounded by \(C_{H}/M\) along the entire member range by \eqref{eq:8} and the group lower bound, using \(M\log ^{2}(C_{H}s/M)\le C_{H}s^{2}T_{s}^{2}\). Here subscript \(H\) permits dependence on the fixed spread and cap parameters. By \eqref{eq:9} and its curvature consequence the difference from the conditional member average costs \(\le C_{H}\sqrt{Q_{*}/M}\) per unit. Replacing the full member price in this signed drift therefore costs \(\le \eta Q_{*}+C_{H,\eta }J\). The resulting grouped singleton output at the unshifted slope cancels the linear donor term by \(\lambda A=-T\) on those columns. More explicitly a source \(i\) contributes \(b_{i}(T_{gi}+\sum _{j}\lambda _{j}A_{ji})\) times the common \(WEg_{g}(Y)\) in row \(g\). Every \(j\) with \(A_{ji}\) nonzero in that expression is either \(i\) itself or an actual singleton child, so no derivative at a clipped donor has been replaced by an equality. The additional lower-threshold slope on output helps and the negative scale slope costs at most \(CW_{0}MJ/s\le CJ\). Omit these columns from \eqref{eq:10} by its inactive column observation; they have no reserve. Positive donor restoration in a row with an inactive recipient needs no reserve.

If \(M\) and all singletons are \(\le C_{1}J\), first apply \eqref{eq:10}--\eqref{eq:11} on these singletons and then replace the member derivatives only on the high terminal terms, now with coefficients \(\le CM\). The cost is \(\le \eta Q_{*}+C_{H,\eta }J\) since \(M\le C_{1}J\). In either case the remaining terminal field is the grouped high field. A group loss after this replacement is \(\le CsX_{g}\) and every relevant \(y_{i}\) is comparable to \(X_{g}\) by \eqref{eq:3} and \(K_{1}/H_{0}\) large. Thus the same lower-threshold payment applies. The remaining scale losses are as in \S 8.

The effective rate row \(r_{g}\) at a physical sample is the high terminal group field plus \(\Lambda _{g}\) times the high donor field in this linkage. It is \(\le C\sqrt{MD_{*}}\) in magnitude. For \(D_{*}\ge M\) use the high-only estimate \(CM\). Otherwise all linked monomials are \(O(M)\) by paths. Adding back the singleton field changes the effective row by zero column by column, so original balance proves the bound. Its oscillation over physical samples is \(\le C\sqrt{sME}\) by the high-only expression.

Replace the unshifted expected slope by the slope at \(z\) before averaging scale and patch. Its mean change is \(\le C_{H}\sqrt{s/M}\sqrt{sD_{*}}\) by \eqref{eq:6} in roots, the lower bound on the contributing member and Cauchy--Schwarz on the \(O(s)\) probability of a nonzero count. This costs \(\le C_{H}J\) after multiplication by \(W_{0}\sqrt{MD_{*}}\). There is no controlled bonus on those rows.

For a permutation \(x\) of the full samples write \(p(x,g)=W(x)g_{g}(z(x))\) and let \(r(j,g)\) denote the effective row evaluated at sample \(j\). Each permutation has its own probability law for the members, patches and scale. The oscillation of \(p\) across any two permutations and choices on contributing rows is at most
\[
C_{H}W_{0}[\sqrt{s/M}+\log (C_{H}s/M)/\sqrt{s}]\sqrt{J}
\]
by \eqref{eq:6}, \eqref{eq:13} and the root variation of \(z\). Its product with the rate oscillation is \(\le C_{H}J\), using \(\sqrt{M}\log (C_{H}s/M)\le C_{H}sT_{s}\). Fix any one physical sample as a common reference for all rows, independently of the choices defining \(p\).

At the reference sample let \(J_{yx}\) denote the sum of the resident rate coefficients on all arrows from projected vertex \(x\) to \(y\) in this linkage. The physical rates out of \(x\) are \(J_{yx}\) times its missing monomial \(a_{x}\). Write
\[
\Delta f(x)=\sum _{y}J_{yx}(f(y)-f(x)).
\]

Let \(\pi \) be the normalized positive stationary vector of this finite irreducible matrix of rates, so \(\sum _{x}\pi _{x}\Delta f(x)=0\) for all \(f\). Its entries have a uniform positive lower bound on the compact resident box by the anchored inverse construction. These stationary weights are local to the linkage.

For every vertex \(x\) pair its group counts plus \(\Lambda \) times its donor multiplicities with \(g(z)\), and call the resulting height \(H(x)\) (local to this calculation, distinct from the numerator \(H\) of \S 4). On the singleton vertices \(\Delta H=0\) by the column identity, since these donors are uncontrolled. At a high vertex choose one complete expansion. By \eqref{eq:6} every expansion has the same height because the monomial ratios are bounded. On the forward-closed set inside high expansions the selector therefore makes the price of \(Y_{i}\) equal to the sum of the chosen child prices for every departure. These prices and the actual \(\Lambda \) prices agree at terminals and both have zero change at donors. Apply the preceding maximum argument in both directions with \(B=0\). This identifies each such price and hence the high height with the price of its fixed expansion. The reference pairing is \(W\) times \(\sum_{x\text{ high}}a_x\Delta H(x)\) by the definition of the effective row.

For high vertices the ratios \(a_{x}/\pi _{x}\) lie between \(l\) and \(U\) times the represented monomial at \(z\). Choose the selector margin larger than \(\log (U/l)\) and the within-vertex and within-donor \(\log \) ratio bounds. These constants use only finite substitutions, compact resident bounds and \(z/y\le 2\). In particular they are independent of \(H_{0}\).

Thus \(H(x)<H(y)\) implies \(a_{y}/\pi _{y}\le a_{x}/\pi _{x}\) by \eqref{eq:6}.

To see the sign directly, extend the indicator of each strict upper level set of high vertices harmonically to the singleton vertices. The finite boundary problem has a positive inverse. A negative minimum of a supersolution with nonnegative boundary values propagates along positive edges until reaching the boundary, which is impossible. This gives uniqueness, hence existence by finite dimensionality. The extension \(F\) takes values in \([0,1]\) by comparison with constants. Its \(\Delta \) is nonnegative at low boundary vertices and nonpositive at high boundary vertices in the upper level set.

Write \(c_{0}<\dots <c_{m}\) for the distinct heights on the high vertices. For \(k\) from 1 to \(m\) let \(U_{k}\) consist of high vertices of height at least \(c_{k}\) and let \(F_{k}\) extend its indicator harmonically. The following identity holds first on high vertices by telescoping and then on singletons by uniqueness,
\[
H=c_0+\sum_{k=1}^m(c_k-c_{k-1})F_k.
\]

Set \(\gamma _{k}=\max _{y\in U_{k}}a_{y}/\pi _{y}\). Since \(\Delta F_{k}\) vanishes on singletons, stationarity gives
\[
\sum_{x\text{ high}}a_x\Delta F_k(x)=\sum_{x\text{ high}}\Big(\frac{a_x}{\pi_x}-\gamma_k\Big)\pi_x\Delta F_k(x)\ge0.
\]

On \(U_{k}\) both the parenthesis and \(\Delta F_{k}\) are nonpositive. Outside \(U_{k}\) on the high vertices both are nonnegative by the ordering just proved and the minimum property of the boundary value zero. All gaps \(c_{k}-c_{k-1}\) are positive. Summing proves the reference sign, including the constant case where the sum is empty.

Average the reference sign first over the local law for each permutation \(x\). With \(P(x,g)\) denoting the resulting mean price, this gives \(\sum _{g}P(x,g)r(j,g)\ge 0\) for every sample \(j\). Average independently over \(x\) and \(j\). Each \(x(g)\) is uniform, so the result is \(\sum _{g}E_{x}P(x,g)E_{x}r(x(g),g)\ge 0\). For each row its difference from the assigned mean \(E_{x}[P(x,g)r(x(g),g)]\) is
\[
\frac12E_{x,y}[(P(x,g)-P(y,g))(r(y(g),g)-r(x(g),g))],
\]
where \(x\) and \(y\) range over the finite uniform permutation law. The bound on the product of oscillations applies by integrating the price difference successively under the two local laws. This costs at most \(C_{H}J\) after summing over groups. No common realization of auxiliary draws for all permutations is required. Thus the exact regime has the required sign up to the stated costs.
\end{proof}

\subsection{Choice of constants and conclusion at primary samples}

The order matters because the spread and cap thresholds can be very large. The following choices are read from top to bottom. Each row may use the preceding choices.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\renewcommand{\arraystretch}{1.22}\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.10\linewidth}>{\raggedright\arraybackslash}p{.32\linewidth}>{\raggedright\arraybackslash}X@{}}\toprule
\textbf{Order} & \textbf{Fix} & \textbf{Purpose}\\\midrule
1 & Resident boxes, graph witnesses and donor shift horizon \(n\) (\S 2) & Obtain uniform rate comparisons and a donor inverse.\\
2 & Finite comparisons and selector & Set the margin in \eqref{eq:6} independently of \(H_{0}\).\\
3 & \(K\), patch lengths, exchange shares & Control the correction and divide the available exchange among finitely many estimates.\\
4 & Reserve shares, then \(Q_{1}\) & Pay the two uses of \eqref{eq:10} without spending the output integral.\\
5 & \(A\), then \(H_{0},\varepsilon \) and \(K_{1}\) & Pay the \(W_{0}M\) allowance by the path estimate. Increase \(K_{1}\) as needed for the exact regime.\\
6 & \(P,K_{c},B_{c}\), then enlarge \(C_{1}\) & Bound jumps, ensure price restoration, then fix the large-column threshold in \S 9.2.\\
7 & Primary threshold \(c_{0}\), tube size, then cap bound & Ensure the comparisons of \S 8 and absorb the remaining errors uniformly for smaller \(\delta \).\\
\bottomrule\end{tabularx}\end{minipage}\par\medskip

Here \(C_{1}\) can be enlarged after fixing the cap amplitudes because increasing the threshold only narrows the large-column case. The coefficient of \(W_{0}M\) in \S 9.1 is bounded independently of the spread thresholds and \(\varepsilon \). Factors depending on the cap amplitudes in elementary input bounds are absorbed by shrinking the tube, and the choice covariance multiplier is made small for fixed \(\varepsilon \). Constants multiplying \(J\) need not be small.

For clarity on the last absorptions, let \(N_{Q}\ge 1\) bound the number of uses of Young'\(s\) inequality against the exchange after summing the finitely many arrows, groups, members and permutations. Take each charge at most \(Q_{*}/(2N_{Q})\), incorporating finite conditional probability ratios in the corresponding \(J\) constant. This leaves half of the exchange, even when the stationary coefficient term has been paid before the shift limit. For the exterior of the primary event make the allocation directly with conditional \(Q\) before multiplying by the common cutoff. The reserve split following \eqref{eq:10} involves no \(Q\). The integral bound \eqref{eq:11} pays the entire output integral and uses none of that reserve.

With \(\eta \) shares absorbed, the averaged main cost derivative is bounded above by \(CJ-cW_{0}\) average \(I_{*}+CsW_{0}\) average \(L_{*}\) minus the additional positive gains of \S 8. The latter pay the extra terms of \eqref{eq:12}. Average the physical correction over the same full samples. Since \(W_{0}\ge 1/(\delta +sT_{s})\) and \(sW_{0}\le 1/T_{s}\), for sufficiently small tube and cap the forcing and selective loss absorb into their opposite signs. This leaves an upper bound \(CJ\) for the total reaction derivative.

\section{Unequal diffusion and admissible testing}

We return to the two-point calculation in \S 1. At fixed scale, changes in the selected value and donors affect only one argument of \(G\) in this slot. The positive square in the outer Hessian absorbs the remaining mixed terms, with an error controlled by the square-root gradient energy. We then justify the product test and treat samples outside the primary event.

\begin{proposition}[Diffusion in one slot]
On positive inputs in the localized region the following bound holds almost everywhere in concentration space, uniformly in the cap \(\delta \) and without imposing the primary event.

Write \(D_{d}=\diag (d)\). In a physical slot, for any increment \(\xi \) let \(I=\sum \xi _{i}^{2}/u_{i}\). For the localized kernel \(\Phi \) including its member weights we have
\begin{equation}\label{eq:15}
D_{\mathrm{slot}}^{2}\Phi [\xi ,D_{d}\xi ]\ge -C(1+|\log \delta |)I.
\end{equation}
\end{proposition}\begin{proof}

It suffices to consider one member choice at a time. No primary event is imposed. For a linear differential with distinguished coordinate contribution \(a\) and remaining contributions \(b,c\) on \(\xi ,D_{d}\xi \) respectively, use
\[
(a+b)(da+c)=da^{2}/2-(d^{2}b^{2}+c^{2})/(2d)+(da+db+c)^{2}/(2d).
\]

Each residual square is bounded by \(CI\) times the sum of squared residual coefficients weighted by their concentrations. Here \(d\) is the distinguished diffusivity. Under physical substitution \(dy=du_{i}/\pi _{i}-(u_{i}/\pi _{i})d\log \pi _{i}\), its resident coefficients are \(O(y)\).

In the outer term \(C_{0}dH\otimes dH\) retain the terminal coefficient, bounded below by \(cl(y)\). Its residual costs \(O(I)\) since
\[
C_{0}[\sum _{b\le Ct^{2}}bl(b)^{2}+t^{4}\ell ^{2}+y^{2}l(y)^{2}]\le C.
\]

Retain a fixed fraction of \(C_{0}l(y)^{2}\xi _{i}^{2}\). In \(-WD^{2}H\), the extra \(yy\) terms from the scale have coefficient bounded by \(CW(l(y)+1/t)\) and use an arbitrarily small fraction of the retained term by \S 5; their resident pieces are bounded using the factor \(y\). For scale--donor terms use Young'\(s\) inequality and
\[
W^{2}bH_{tb}^{2}/(C_{0}l(y)^{2})\le CWHbl(b)^{2}/(t^{2}l(y)^{2})\le C.
\]

Terms with one \(dy\) and one resident differential satisfy the same completion bound by \S 5. The \(rr\) and \(br\) terms are bounded directly since \(Wt^{2}\ell \) and \(W\sqrt{b}l(b)\) on \(b\le Ct^{2}\) are bounded.

It remains to treat frozen-scale curvature at fixed resident parameters in the terminal and donor inputs. After the physical substitution the principal part is an average of \(W(-G_{gg})dY_{g}\otimes dY_{g}\), with nonnegative scalar multiplier \(\le C/(tY_{g})\). The upper kink contributes a favorable donor diagonal and the lower first derivatives match. The frozen-scale bonus has only the same favorable kink. Let \(n\) be the total count in this slot. The \(y\) coefficient of \(dY_{g}\) is \(O(1+n)\). An inactive donor has bounded coefficient and \(b\le Cty\). An active uncapped donor has coefficient \(n_{i}/(PaL_{i})\); above the upper cap it is zero. For \(n_{i}\ge 1\) in the active uncapped case \(Y_{g}\ge cb_{i}/t\), by using either \(y\) or the jump. The resident coefficients from \(dy\) are \(O(y(1+n))\).

\begin{itemize}
\item If \(n=0\) retain the terminal. The remaining weighted squares are \(O(ty+y^{2})\), sufficient after division by \(tY_{g}\).

\item If \(n=1\) retain the active uncapped counted donor if present. Otherwise all terms may be bounded directly. The other weighted coefficients after the multiplier cost \(O(1/t)\), and the probability is \(O(t)\).

\item If \(n\ge 2\) the counted active coefficients cost at most \(Cn_{i}^{2}/t^{2}\) each. The rest cost \(\le C(1+n)^{2}/t\). The expectation of \((1+n)^{2}\) restricted to \(n\ge 2\) is \(O(t^{2})\).
\end{itemize}

This proves the required lower bound and leaves a share of the outer terminal square. The chain rule for the prefactor \(\pi _{i}\) in \(\pi _{i}V\) cancels the mixed terminal--resident first-slope terms from the second differential of \(u_{i}/\pi _{i}\) since \(\partial _{r}\partial _{u_{i}}y=-\pi '_{i}/\pi _{i}^{2}\). The pure resident second derivative of \(y\) costs \(O(y)\) times \(Wl(y)\). All other prefactor terms use bounded root-weighted donor and resident derivatives or \(|V|\le C(1+|\log \delta |)\). Cutoff cross terms with the terminal slope use \(|\nabla \chi |^{2}\le C\chi \) and the remaining terminal square, since \(W^{2}\le C_{0}\) times a fixed constant. All other cutoff terms are bounded in \eqref{eq:15} directly. For \(U\) apply the root Hessian and gradient bounds of \S 7. This completes \eqref{eq:15}.
\end{proof}

\subsection*{Passage from smooth tests}

\begin{proof}[Proof of the integrated estimate in Proposition~\ref{barrier}]
There is a direct product test for the smooth kernels needed here. Choose the approximate identity to be a product over slots of nonnegative smooth compact unit-mass densities. For a compactly supported extension \(K\) of the shifted test, the resulting convolution is
\[
\Phi(x_1,\ldots,x_m)=\int K(y)\prod_i\varphi_i(x_i-y_i)\,dy.
\]

Here \(x_{i}\) denotes the full concentration input of slot \(i\). Fix the displacement scale and the inward shift first. For each \(y\) use \eqref{eq:1} on every factor with center \(y_{i}\). Each spatial average agrees almost everywhere in time with the absolutely continuous primitive starting at its initial average. Their joint primitive identities are measurable in time and centers since the smooth factors and derivatives are jointly continuous and the physical inputs have measurable representatives.

By Fubini there is a full-measure set of times at which the primitives agree with the actual averages for almost every center. Take both endpoints there. The ordinary finite product rule for those primitives, integrated between the endpoints and then against \(K\), proves the convolution identity.

All these uses of Fubini are justified on finite intervals. On the support of \(K\) all centers stay in a common compact set. Every factor or derivative is bounded, with concentration support in a fixed compact box, at the chosen smoothing radius. In each differentiated slot the rates are bounded there and the squared concentration gradients are dominated by a box constant times the root gradient squares. One can set gradients to zero on exceptional time slices. Thus the product integrands are dominated by a constant times \(|K|\) times one plus the sum of the slot root gradient squares.

For the spatial integral use independent copies of the domain. For the center integral move the two derivatives inside by bounded differentiation at that fixed radius. The resulting second derivatives are within a single slot. The construction requires only a countable sequence of shifts, radii and caps.

First replace \(y_{i}\) by \(u_{i}/\pi _{i}+\tau _{0}\), all \(b_{i}\) by \(b_{i}+\tau _{0}\), and all missing inputs in \(U\) by their inward shifts. Keep the actual \(\pi _{i}\) and physical cutoffs. On a slightly enlarged domain allowing missing inputs down to \(-c\tau _{0}\) the shifted arguments are still positive, with \(c\) smaller than one quarter of the minimum probability. All preceding diffusion estimates hold there in the following form: on a ball of radius \(<c\tau _{0}/2\) about a nonnegative center, each shifted argument dominates a fixed multiple of the corresponding physical input at the center plus \(\tau _{0}\). The absolute unshifted rescaled member is \(\le Cy\). Thus the weighted square estimates use the center'\(s\) concentrations in their right sides, with uniform constants. The derivative cancellation of the member prefactor still holds. For the expansion of \(U\) the group totals include the shifts of all members. Choose a smooth extension cutoff beyond the smaller enlargement if needed.

At fixed \(\delta \) and shifts the kernel is locally \(C^{1}\) with locally Lipschitz gradient by the cap matching, density averaging and the interior selector estimates. Convolve with positive smooth approximate identities of the indicated radii. Integrating the weak Hessian lower bound gives \eqref{eq:15} for the smooth kernels at their nonnegative centers. For zero physical input the corresponding spatial derivative vanishes a.e. by \(\partial u_{i}=2\sqrt{u_{i}}\partial \sqrt{u_{i}}\). Thus the adverse diffusion terms are bounded by \(C(1+|\log \delta |)F\) after integration. Keep only this bound and first remove the convolution at fixed shifts. Reactions pass by uniform gradient convergence on the compact support.

Group the exchange terms before letting shifts tend to zero. The exact identity of \S 6 persists. Pay the centered probability derivative with a small fraction of \(Q\) and \(CD\) and retain the rest of \(Q\) for the unshifted comparison. Outside that identity all terminal and donor gain slopes are nonnegative. Every physical loss has its own factor. For the terminal \(u_{i}Wl(y)\le C\), and for every nonzero donor derivative \(b_{i}Wl(b_{i})\le C\) on the shifted support. The physical factors are at most the shifted inputs. Remaining resident derivatives are bounded after division, as are cutoff reaction terms at fixed \(\delta \). For \(U\) the only possibly unbounded adverse slope is \(Cl(b_{i})\) in a donor production, where the physical incoming source size \(m\) satisfies \(m\log^{+}(1/b_{i})\le C(D+1)\) using the unshifted \(b_{i}\) and the incoming directed entropy term, since the normalized target is \(\le Cb_{i}\). These are integrable dominators on finite intervals.

For a direct one-sided passage, let \(R_{n}\) denote the entire signed reaction contribution at shift \(n\) after averaging permutations and member choices, including the averaged one-point term. The preceding estimates give \(R_{n}\le \Phi _{\mathrm{dom}}\) for a common integrable \(\Phi _{\mathrm{dom}}\) at fixed \(\delta \). Finite-time positivity gives \(R_{n}\to R\) pointwise almost everywhere. Apply \S\S~6--9 and the complement estimate below to this unshifted expression, retaining the exchange share after the stationary coefficient error. They give \(R\le B_{0}\) with \(B_{0}\) integrable on time and sampled space (\(a\) constant times \(J\) plus the cutoff transition terms). Therefore \(\max (R_{n},B_{0})\) converges to \(B_{0}\) and is bounded in absolute value by \(|\Phi _{\mathrm{dom}}|+|B_{0}|\). Replacing \(R_{n}\) by this larger expression and using dominated convergence gives the desired upper bound. This avoids any assumption on integrability of the negative part of \(R\). At fixed shift the same argument is available with the shifted reaction itself as upper target when removing convolution. The integrated adverse diffusion bound is kept unchanged in both steps. The bounded endpoint values converge by continuity. No shifted input need obey a physical equilibrium equality.

\par\smallskip\noindent\emph{Complement of the primary event.}

Average \(J\) over slots in space. By Poincar\'e and
\[
\langle (\sqrt{u_{i}}-\sqrt{m_{i}})^{2}\rangle \le 2\langle (\sqrt{u_{i}}-\langle \sqrt{u_{i}}\rangle )^{2}\rangle ,
\]
its integral is \(\le CB\). A physical cutoff transition occurs at fixed root distance from the means, so its probability is \(O(F)\). Terms where reaction differentiates the cutoff cost at most \(C(1+|\log \delta |)F\).

Where \(J>c_{0}s\), all physical missing totals are \(\le C(s+E)\le CJ\). If the product cutoff is nonzero then \(t\le CJ\). Use \eqref{eq:10} and \eqref{eq:11} on all donor columns. The cost beyond the outputs is \(\le \eta Q+C_{\eta }J\) since \(d_{i}^{*}\le Ct^{2},Z\le Ct\) and \(d_{i}^{*}WZ/t\le Ct\). Discard additional positive inputs. Each adverse high term has bounded own factor times its divided slope and a spare missing factor \(O(J)\). The divided ordinary resident derivative is \(O(t)\) times a bounded velocity. All these terms carry the common product cutoff, so the exchange share is absorbed with the same factor.

The localized \(U\) term can occur even when another slot is outside its cutoff. Use \eqref{eq:12} at each contributing slot. Every high incoming term \(mf_{j}(m)\) is \(\le C\sigma \) by \(m\le C\sigma ^{2}\). The diagonal shift contribution costs \(O(\sigma )\) on activity \(b_{i}\le \sigma ^{4}\). For an extra input of size \(m\) into \(i\) with \(P_{i}(b_{i})>0\), if \(m\ge \sqrt{b_{i}}\) then \(\log (1/b_{i})\le 2\log (m/b_{i})\) so the directed cost and \(Cm\) suffice. Otherwise \(m\log (1/b_{i})\le \sqrt{b_{i}}\log (1/b_{i})\le C\sigma \). Thus the cost is \(O(J)\). The one-point correction is always averaged over the same full samples, which has its original integral. Together with the primary estimate, \eqref{eq:15} and the cutoff bounds this proves \eqref{eq:2}.
\end{proof}

\section{Endpoint argument}

\begin{proof}[Completion of Proposition~\ref{barrier}]
On a constant cluster profile in the small-\(s\) tube, edge equality gives \(D=0\) in the root comparisons, even at zero concentrations. All controlled concentrations vanish, and \eqref{eq:4} bounds the donor total by \(Cs^{2}\). An active summand of \(U\) with \(b_{i}>0\) would imply \(b_{i}\le CD\), so \(U=0\) by continuity and the same tree comparisons. All member values in each nonzero group equal its group total by \eqref{eq:3}. Thus for \(s>0\) sufficiently small \(t\ge s/2\) and \(H\ge ct\log (1/t)\). At \(s=0\) the entire cost is zero. At every compact entrance slice \(0<\eta /2\le s\le 2\eta \) of the cluster in this tube the cost is uniformly strictly negative at fixed \(\delta \). All limits at fixed \(\delta \) transfer from constants to the sampled costs by compact support, continuity and \(\Vert u-m\Vert _{1}\to 0\).

Here is a single contradiction covering both types of approach. Let \(x\) be the continuous proxy for \(s\) obtained by summing the corresponding cutoff averages in \S 1. Fix \(0<l<u\) sufficiently small. At late regular times with \(x<u\) the mean is in the tube, and on \(l<x<u\) the cost has the fixed entrance gap for any fixed small cap. This follows by the compact cluster argument above, taking the slice slightly wider than \([l,u]\). Choose caps \(\delta _{n}\) decreasing to zero from one such cap. Set \(G_{n}=-C_{\delta _{n}}/(1+|\log \delta _{n}|)\). Along a sequence of regular times approaching the chosen face, \(x\) and every fixed \(G_{n}\) tend to zero.

Choose \(\kappa >0\) below both half the fixed normalized entrance gap for \(G_{0}\) and \(1/4\). At every sufficiently late regular time \(a\) with \(x(a)<l\) the limit of \(G_{n}(a)\) as \(n\) increases exceeds \(\kappa \). Indeed all inputs are positive a.e. there, the normalized negative of \(V\) tends to one pointwise on the support, and dominated convergence gives the integral of the product cutoff. The bounded \(U\) correction disappears after division. The product cutoff integral is uniformly close to one on this late region by concentration near the means. No uniformity of the cap limit in \(a\) is used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Choose a late regular \(a\) along the face sequence with \(x(a)<l\) and \(C\int _{a}^{\infty }B<\kappa /2\). Choose \(n\) with \(G_{n}(a)\ge \kappa \). Then take \(b>a\) later on that sequence with \(x(b)<l\) and both \(G_{0}(b),G_{n}(b)<\kappa /2\).

\textbf{No exit.} If \(x\) stays below \(u\) on \([a,b]\), \eqref{eq:2} gives \(G_{n}(a)\le G_{n}(b)+\kappa /2\), impossible.

\textbf{Last exit.} Otherwise the closed set where \(x\ge u\) has a last point \(\tau _{+}\) in this interval. By continuity and density of regular times there is a regular \(c\) strictly between \(\tau _{+}\) and \(b\) with \(l<x(c)<u\). On \([c,b]\) apply \eqref{eq:2} to \(G_{0}\) to get \(G_{0}(c)<\kappa \), also impossible.

This excludes every boundary cluster point. The compactness argument in \S 1 now gives the claimed essential \(L^{1}\) convergence, since every sequence on the regular tail has a subsequence converging to \(q\).
\end{proof}

\appendix
\section{What the Lean theorem states}

The theorem checked in Lean is \texttt{SpatialRDAttractor.spatialGlobalAttractor}. In the code \(q\) denotes a positive reference balance point in any class and \(r\) denotes the limit called \(q\) here. This appendix records the formulation so that the assumptions can be compared with the statement of Theorem 1.1 without following the construction of the barrier.

\textbf{Domain and kinetics.} Space is a finite real coordinate space with volume restricted to a nonempty bounded connected open set and normalized to mass one. Near each boundary point the domain is the positive side of a \(C^{1}\) function vanishing there with nonzero derivative. Species and reactions form finite sets. Rate constants and constant diffusivities are strictly positive. The assumptions include a positive linear invariant and a positive balance point. Membership in a class is equality against all linear invariants.

\textbf{Solution.} The Neumann identity uses jointly measurable representatives for the concentrations \(u\) and the square-root gradients \(p\), a.e. nonnegative concentrations and locally square-integrable \(p\) on finite time cylinders. The initial data are measurable, a.e. strictly positive and essentially bounded. The identity includes the initial trace. It tests smooth functions of the concentrations with compactly supported derivative against smooth compactly supported ambient space-time functions vanishing from the terminal time onward. The latter may be nonzero on the spatial boundary. Write \(\mu\) for the normalized volume, \(g_k=(2\sqrt{u_i}\,p_{ki})_i\) for the reconstructed concentration gradient in direction \(k\) and \(\mathcal D=\diag(d_i)\). For every \(T>0\), concentration test \(\varphi\) and space-time test \(\eta\) as above, the identity is
\[
\begin{aligned}
&\int_0^T\!\!\int_\Omega
  \Bigl\{\partial_t\eta\,\varphi(u)+\eta\,D\varphi(u)[R(u)]\\
&\qquad {}-\sum_k\bigl(\eta\,D^2\varphi(u)[g_k,\mathcal Dg_k]
     +\partial_k\eta\,D\varphi(u)[\mathcal Dg_k]\bigr)\Bigr\}\,d\mu\,dt\\
&\hspace{4em}=-\int_\Omega\eta(0,x)\,\varphi(u_0(x))\,d\mu(x).
\end{aligned}
\]
Here the tests are smooth on their full ambient spaces. The initial trace enters through the right-hand side, independently of the representative chosen at \(t=0\).

\textbf{Sobolev convention.} For almost every positive time and each \(i\), the pair \((\sqrt{u_{i}},p_{i})\) is a strong \(L^{2}\) limit of ambient \(C^{1}\) functions and their coordinate gradients on the domain. No zero boundary trace is imposed. The proof uses this completion definition directly. A separate equivalence theorem with a distributional definition of Sobolev space is outside the formalization.

\textbf{Conclusion.} The theorem supplies the positive balanced equilibrium, its uniqueness among positive field zeros in the mean class, spatial integrability at almost every nonnegative time and the essential-time \(L^{1}\) limit. The input is a global solution. Its existence and uniqueness are separate questions. Entropy dissipation and the domain Poincar\'e inequality are derived in the development.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\renewcommand{\arraystretch}{1.22}\setlength{\tabcolsep}{4pt}
\footnotesize
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}X@{}}\toprule
\textbf{Part of the argument} & \textbf{Lean source} & \textbf{Declaration}\\\midrule
No-flux reduction & \texttt{EntryNeumann} & \texttt{Neumann.distributional}\\
Finite-time positivity & \texttt{EntryPositivity} & \texttt{positive}\\
Entropy dissipation & \texttt{EntryLawDissipation} & \texttt{Law.dissipates}\\
Harmonic sign & \texttt{HarmonicSelector} & \texttt{harmonicSelector}\\
Barrier construction & \texttt{ScaledFace} & \texttt{scaledFaces}\\
Endpoint exclusion & \texttt{CappedExclusion} & \texttt{excludeCappedFace}\\
Domain estimate & \texttt{SmoothDomain} & \texttt{DefiningBoundary.poincare}\\
Reduced spatial tests & \texttt{DomainConvergence} & \texttt{Distributional.converges}\\
Main theorem & \texttt{SpatialGlobalAttractor} & \texttt{spatialGlobalAttractor}\\
\bottomrule\end{tabularx}\end{minipage}\par\medskip

The table gives the original file stems and declaration names. The original verification used Lean 4.30.0. The only reported axioms are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The prose and the formal proof are separate presentations.

The source snapshot comprises 1,262 local modules. Its identifier is the
SHA-256 digest of the sorted source checksum file \texttt{SOURCES.sha256}.
\begin{center}\footnotesize\ttfamily 20031b569ba17139351b249faadb0b39922ead7b4c835764e190b2036cbb0262\end{center}
The entry point is \texttt{proofs/SpatialRDAttractor/SpatialGlobalAttractor.lean}.
The \href{https://github.com/lixiviant-ai/palomar-spatial-global-attractor/tree/0eb5b80ace1032e29cf2719d1858a1eb16d84de4}{public Lean 4.35.0 port} groups these files into sections labelled by their original stems. The file \texttt{Solution.lean} contains the final theorem. Its statement is unchanged. The port has Git revision
\begin{center}\footnotesize\ttfamily 0eb5b80ace1032e29cf2719d1858a1eb16d84de4\end{center}

\section{Alternative estimates}

The main proof uses a smooth scale density, weak curvature bounds, finite yields and minimizing trees. The four arguments below give other ways to verify individual steps. Each uses the notation of the indicated section.

\subsection{Averaging over two intervals (\S 5)}

In \S 5 one can replace the smooth scale density by the following law. Take \(a=tUV\) with \(U,V\) independent uniform on \([9/8,5/4]\). The support lies inside \([5/4,7/4]\) after division by \(t\). Write \(Af(t)=Ef(tU)\) and \(Ef(t)=10f(5t/4)-9f(9t/8)\), where the latter \(E\) is an endpoint operator. For continuous \(f\) the fundamental theorem gives \(t(Af)'=Ef-Af\). Applying this twice gives \(t^{2}(A^{2}f)''=E^{2}f-3EAf+2A^{2}f\). Both identities for derivatives annihilate constants. If \(|f-b|\le M\) on \([t,2t]\), the first and second derivatives of \(A^{2}f\) are bounded by \(20M/t\) and \(420M/t^{2}\). For \(f\) equal to a continuous function times a measurable indicator, \(Af\) is continuous by the interval primitive, so the first derivative estimate for \(A^{2}f\) still holds. This handles the upper switch in the donor formula. The product law has bounded continuous density, given by 64 times the length in \(\log \) coordinates of the intersection of \([9/8,5/4]\) with \([4r/5,8r/9]\) for product \(r\). Thus averaging the upper switch still gives locally bounded weak curvature. These endpoint formulas replace the smooth-density argument for this choice.

\subsection{Curvature by increments (\S 5)}

An equivalent approach for the lower bound on \(V''\) in \eqref{eq:8} uses increments. Write \(h(z)\) for \(H\) along the actual selected step, \(F\) for \(H\) varying only the external scale, and \(g\) for its selected slope at fixed scale evaluated at the original inputs. For small \(z,h(z)-F(t+z)-zg(t+z)\) lies in \([-Cz^{2},0]\) with \(C\) of order \(1/y\). This follows by integrating the fixed-scale supporting inequalities at the new scale. Put \(v=h'(0)>0\) and \(M=|F''(t)|/2+|g'(t)|+1\). Then \((h(z)-h(0)-zv)/z^{2}\) lies in \([-C-M,M]\). In the corresponding quotient for \(V\) the outer Taylor term tends to \(V_{\mathrm{outer}}''(H)v^{2}/2\) and the remaining term equals \(-W\) times the preceding quotient. If \(HM\le v^{2}/16\), the quotient for \(V\) lies between \(R/16\) and \(R+W(C+M)\) for sufficiently small nonzero \(z\), with \(R=Wv^{2}/H\). Only the upper bound \(M\) enters the smallness condition. This argument also works at a switch where an ordinary second derivative of \(h\) is unavailable.

\subsection{Choosing one departure at each donor (\S 7)}

There is also a direct proof of the activity estimate \(b_{j}\le C(v\sigma ^{K}+D)\) in \S 7 that avoids constructing the convex list for this step. On the uncontrolled forward closure of \(j\), give terminal members price \(\log (X_{g}+v)\) and donor \(k\) price \(V_{k}=\sum _{g}\Lambda _{gk}\log (X_{g}+v)\). Take lengths \(W\) from the column sums of \(N\) on donors and zero on terminals. Each donor price is the mean of the total child price, while the mean total child length is strictly smaller than the donor length. Choose a positive-rate departure whose total child price is smaller, or equal with strictly smaller total child length. Such a choice exists since if no price is smaller all positive-weight prices are equal. Every child that can reach its parent must be the sole missing child, by exclusion of controlled cycles. Thus on each edge within a strongly connected component the pair (price,length) decreases strictly in lexicographic order. The chosen edges are acyclic.

Now prove \(u_{k}\le C_{\mathrm{tree}}(\exp V_{k}+D)\) in reverse order. This holds with \(C_{\mathrm{tree}}=1\) at terminal members. If one child has amount \(\le 2C_{\mathrm{tree}}D\) then the whole product is \(\le 2C_{\mathrm{tree}}D\) because all missing amounts are at most one. Otherwise each child satisfies \(u_{l}\le 2C_{\mathrm{tree}}\exp V_{l}\), so their product is at most \((2C_{\mathrm{tree}})^{d}\exp V_{k}\) for \(d\) children. Apply the one-edge comparison. All constants may be taken uniformly since only finitely many acyclic relations and departures occur. A positive score gives \(\exp V_{j}\le v\exp (-K\log (1/\sigma ))\). The controlled case and the path from \(i\) to \(j\) are as before. The finite direction sets in \S 9 are still needed.

\subsection{Price comparison by modified concentrations (\S 9.1)}

The following argument for the two price bounds of \S 9.1 uses the same proxy \(d\) and avoids searching for minimizing trees separately at each physical sample. Write \(h=J+\varepsilon M/s\) and work with \(s\le \varepsilon \le 1\). Then \(R_{0}\le h\) and \(sh\le R_{0}\). Take the primary event small enough that \(u_{i}\le 3s/2\) for missing \(i\), and take \(\varepsilon \) small enough that \(h\le s\). Thus \(T=3s\) bounds \(u_{i}+h\). At a fixed sample put \(w_{i}=R_{0}\) when singleton \(i\) is in the projected linkage and \(w_{i}=u_{i}+h\) otherwise. Set \(P_{i}=-\log w_{i}\) on the missing species and zero elsewhere. For a high vertex \(a\), its product at \(w\) is at most \(C(m_{a}+Th)\). Indeed if one original factor is at most \(h\), that factor after replacement is at most \(2h\) and another is at most \(T\). Otherwise every factor increases by at most a factor two. For an arbitrary singleton departure \(i\to a\) the product at \(w\) is at most \(Cw_{i}\). When \(i\) is linked, this follows by closure and \(Th\le 3R_{0}\). Otherwise use the uninflated edge comparison and the same product argument with spare bound one. Every terminal price is at least \(P_{i}-C\) by \eqref{eq:3} and the root discrepancies. For a linked terminal the marked bonus gives the stronger lower bound \(-\log (sh)-C\).

Summing these local inequalities on one finite tree for each minimal yield loses a bounded amount. Every other yield dominates a minimal one and prices are nonnegative. Thus all completed prices dominate \(P\) up to a uniform additive error. For an assigned finite route the same calculation leaves its last price or departure unevaluated. Using \eqref{eq:5} on the route and the baseline on the remainder yields \(V_{i}\ge P_{i}+\rho (x-P_{j})-C\) for the actual donor price \(V\), with \(x\) either \(V_{j}\) or the sum of \(P\) on a prescribed departure from \(j\). Here \(\rho >0\) is fixed before the small parameters. One can use the better of this and the baseline. Multiplying by target multiplicities preserves this gain for any one occurrence. This gives the asserted segment bound since \(P_{j}=-\log R_{0}\) on linked singletons. For a terminal use \(sh\le Th\). One may compress any fixed path for each ordered pair of high vertices by stopping at the first terminal and otherwise retaining only high vertices. There are finitely many pairs, so one can take the minimum of their positive thresholds.

For the forcing bound take \(0<m\le R_{0}\). For a fixed constant \(L\) we have \(d_{g}\le L(X_{g}+h)\le L(X_{g}+m)R_{0}/(sm)\). Write \(w\) for the yield column of \(j\) in this paragraph only. The threshold in the fee exceeds \((\sum w)(\log L-\log s)\) by the choice of \(K\) and comparability of \(\sigma \) and \(s\). Using \(\log (R_{0}/m)\le R_{0}/m\) and \(\log m\le \log R_{0}\) gives
\[
mf_{j}(m)\le m\max (0,V_{j}+\log R_{0})+(\sum w)R_{0}.
\]

This argument works also when the fee is zero. Since \(w_{i}\ge R_{0}\) for the original replacement masses, the reachable price gain above pays the positive part for every reachable donor after multiplication by \(\rho \). Summing over finitely many choices only changes the constants.

\end{document}